\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,hmargin=0.80in,vmargin=0.78in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,esint,enumitem,needspace}
\usepackage{comment,placeins}
\usepackage[dvipsnames]{xcolor}
\usepackage{amsmath,amssymb,mathtools,amsthm,booktabs,array,multirow,microtype}
\microtypesetup{expansion=false}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,backref=page,linktoc=all,bookmarksdepth=3,pdfborder={0 0 0}]{hyperref}
\newcommand{\doi}[1]{\mbox{\url{https://doi.org/#1}}}
\newif\ifrevision
\revisionfalse
\newcommand{\namedref}[2]{%
  \ifrevision #1~\ref{#2}\else
    \hyperref[#2]{#1~\ref*{#2}}\fi}
\DeclareRobustCommand{\Thmref}[1]{\namedref{Theorem}{#1}}
\DeclareRobustCommand{\Thmpartref}[2]{%
  \ifrevision Theorem~\hyperref[#1]{\ref*{#1}\textup{(#2)}}\else
    \hyperref[#1]{Theorem~\ref*{#1}\textup{(#2)}}\fi}
\DeclareRobustCommand{\Lemref}[1]{\namedref{Lemma}{#1}}
\DeclareRobustCommand{\Propref}[1]{\namedref{Proposition}{#1}}
\DeclareRobustCommand{\Corref}[1]{\namedref{Corollary}{#1}}

\DeclareRobustCommand{\Probref}[1]{\namedref{Conjecture}{#1}}
\DeclareRobustCommand{\Secref}[1]{\namedref{Section}{#1}}
\DeclareRobustCommand{\Subsecref}[1]{\namedref{Subsection}{#1}}
\renewcommand{\eqref}[1]{\ifrevision\textup{(\ref{#1})}\else
  \hyperref[#1]{\textup{(\ref*{#1})}}\fi}
\renewcommand*{\backref}[1]{}

\renewcommand*{\backrefalt}[4]{\ifnum#1>0\nobreak\hspace{0.4em}{\footnotesize\color{blue}#2}\fi}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}{Conjecture}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\DeclareRobustCommand{\Fullcite}[2][]{%
  \hyper@linkstart{cite}{cite.#2}%
  \begingroup
    \def\hyper@@link[##1]##2##3##4{##4}%
    \if\relax\detokenize{#1}\relax\cite{#2}\else\cite[#1]{#2}\fi
  \endgroup
  \hyper@linkend}

\makeatother
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Sph}{\mathbb S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\av}{\fint}
\makeatletter
\g@addto@macro\normalsize{%
  \setlength{\abovedisplayskip}{3.5pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayskip}{3.5pt plus 1pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{2pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{2.5pt plus 1pt minus 1pt}%
  \setlength{\jot}{2.5pt}%
}
\makeatother
\allowdisplaybreaks[3]
\newcommand{\cC}{\mathcal C}
\newcommand{\cM}{\mathcal M}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\DeclareRobustCommand{\Tabref}[1]{\namedref{Table}{#1}}
\makeatletter
\renewcommand\l@section{\@tocline{1}{.05em}{0pt}{}{\bfseries}}
\renewcommand\l@subsection{\@tocline{2}{0pt}{1.5pc}{5pc}{}}
\renewcommand\l@subsubsection{\@tocline{3}{0pt}{3pc}{5.5pc}{}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {.85\baselineskip plus .2\baselineskip minus .1\baselineskip}%
  {.22\baselineskip}%
  {\normalfont\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {.6\baselineskip plus .2\baselineskip minus .1\baselineskip}%
  {.14\baselineskip}%
  {\normalfont\bfseries}}
\makeatother
\AtBeginDocument{\begingroup\fontsize{9}{11}\usefont{OT1}{lmr}{m}{n}\endgroup}
\newcommand{\PaperTitle}{A sharp Dini criterion for multilinear singular integrals at the double L1 endpoint}
\title[A sharp Dini criterion at multilinear endpoints]{A sharp Dini criterion for multilinear singular\\ integrals at the double $L^1$ endpoint}
\author[X. Cen]{Xi Cen}
\address{Xi Cen, School of Science, China University of Mining and Technology-Beijing, Beijing 100083, People's Republic of China}
\email{xicenmath@gmail.com}
\date{Research manuscript, revision D17-R13}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={Xi Cen}}
\begin{document}
\begin{abstract}
For $d\ge2$ the Dini condition on $\omega$ is necessary and sufficient for each uniform bound
\[
 T_\Omega,\ T_\Omega^*,\ T_\Omega^{**}\colon L^1(\R^d)\times L^1(\R^d)\longrightarrow L^{1/2,\infty}(\R^d)
\]
over mean-zero spherical kernels with modulus at most $\omega$. The best constants are comparable to $\int_0^1\omega(t)\,\mathrm dt/t$, even for odd kernels or even kernels invariant under block permutations. For integers $L\ge1$, the sharp order $\sum_{j=0}^L\omega(2^{-j})$ for radius ratios up to $2^L$ already holds on one annulus. For every non-Dini modulus we construct one even permutation-invariant kernel in the class and one nonnegative $f\in L^1(\R^d)$ such that $T_{\Omega,\epsilon}(f,f)\to+\infty$ almost everywhere through all inner radii $\epsilon\downarrow0$. For $k\ge2$ factors in $L^1$ with $d(k-1)\ge2$, the same integral gives the sharp weak-type bounds and characterizes almost everywhere convergence throughout the class.
\end{abstract}
\maketitle
{\setlength{\parskip}{0pt}
\renewcommand{\Thmref}[1]{Theorem~\ref*{#1}}
\renewcommand{\Propref}[1]{Proposition~\ref*{#1}}
\renewcommand{\Corref}[1]{Corollary~\ref*{#1}}
\renewcommand{\Lemref}[1]{Lemma~\ref*{#1}}
\tableofcontents}
\clearpage
\section{Introduction}\label{sec:intro}
\subsection{Background and motivations}\label{subsec:background}

For $d\ge2$ the Dini integral of a prescribed modulus determines weak type on $L^1\times L^1$ and the order of the best constants for the principal value and both maximal truncations. If it diverges, the truncations for one kernel tend to $+\infty$ almost everywhere on a fixed pair $(f,f)$. The criterion extends to $k\ge2$ factors in $L^1$ when $d(k-1)\ge2$.

Let $m\ge2$ and $d\ge1$ be integers. Write $\vec y\coloneqq(y_1,\ldots,y_m)\in(\R^d)^m$ with Euclidean norm $|\vec y|$, and let $\nu$ be normalized surface measure on $\Sph^{md-1}$.
For $\vec f=(f_1,\ldots,f_m)$ and $0<a<b\le\infty$, define
\begin{equation}\label{eq:ann}
 T_{\Omega,a,b}(\vec f)(x)\coloneqq
 \int_{a<|{\vec y}|<b} K_\Omega({\vec y})\prod_{i=1}^m f_i(x-y_i)\dd\vec y,
 \qquad K_\Omega({\vec y})\coloneqq\frac{\Omega({\vec y}/|{\vec y}|)}{|{\vec y}|^{md}}.
\end{equation}
In our estimates $\Omega$ is bounded, real, and measurable on the sphere, with
\begin{equation}\label{eq:zero}
 \int_{\Sph^{md-1}}\Omega(\theta)\dd\nu(\theta)=0.
\end{equation}
For $\epsilon>0$ write $T_{\Omega,\epsilon}\coloneqq T_{\Omega,\epsilon,\infty}$ whenever the tail converges absolutely. We consider the principal value and the two maximal truncations
\begin{equation}\label{eq:ops}
 T_\Omega\coloneqq\lim_{\epsilon\downarrow0}T_{\Omega,\epsilon},\qquad
 T_\Omega^*\coloneqq\sup_{\epsilon>0}|T_{\Omega,\epsilon}|,\qquad
 T_\Omega^{**}\coloneqq\sup_{0<a<b<\infty}|T_{\Omega,a,b}|.
\end{equation}
On $C_c^\infty$ functions the principal value exists by \eqref{eq:zero}. For absolutely convergent tails, $T_{\Omega,a,b}=T_{\Omega,a}-T_{\Omega,b}\to T_{\Omega,a}$ as $b\to\infty$. Thus wherever the principal value exists,
\begin{equation}\label{eq:order}
 |T_\Omega|\le T_\Omega^*\le T_\Omega^{**}\le 2T_\Omega^* .
\end{equation}
Integrals over empty annuli vanish. We consider exponents satisfying
\begin{equation}\label{eq:p}
 1\le p_i\le\infty\quad(1\le i\le m),\qquad
 \frac1p=\sum_{i=1}^m\frac1{p_i},\qquad
 k\coloneqq\#\{i:p_i=1\}\ge2.
\end{equation}

Seeger~\Fullcite{Seeger} (1996) proved weak type $(1,1)$ for the linear principal value with $\Omega\in L\log L$.
For multilinear Calder\'on--Zygmund operators, Grafakos and Torres~\Fullcite{GT} (2002) obtained $(L^1)^m\to L^{1/m,\infty}$ under H\"older regularity and an initial bound. Lu and Zhang~\Fullcite[Theorem~1.1]{LZ} (2014) proved this endpoint under Dini regularity and an initial weak bound. Dami\'an, Hormozi, and Li~\Fullcite[Corollary~6.7]{DHL} (2018) controlled the bilinear maximal truncation by the kernel size, the Dini integral, and an initial operator norm.

For bounded $\Omega$ and $1<p_i<\infty$, Grafakos, He, and Honz\'ik~\Fullcite{GHH} (2018) proved the bilinear strong bound. At $p_1=p_2=1$, Grafakos, He, and Slav\'ikov\'a~\Fullcite[Theorem~1]{GHS} (2019) gave odd $L^q$ examples satisfying the integral H\"ormander condition but failing weak type if $2+(2d-1)/q>2d$. For bounded kernels and $1<p_i<\infty$, Grafakos, He, Honz\'ik, and Park~\Fullcite{GHHP} (2024) proved the multilinear strong bound. Park~\Fullcite{Park} (2025) obtained the maximal bound and a.e.\ convergence along $(\epsilon,\epsilon^{-1})$.

Honz\'ik~\Fullcite[Theorem~1.1, v2]{Hweak} (2026) showed that weak type can fail for a bounded kernel in any dimension if two prescribed exponents equal one. His question in \Fullcite[Section~5, v2]{Hweak} concerns exactly one $L^1$ factor. For $1=p_1<p_2\le\cdots\le p_m$ and $p_2<\infty$, Cen~\Fullcite[Theorem~1.8]{Cen} proved all three bounds on $\R$ for bounded kernels. In $d\ge2$, Cen~\Fullcite[Theorem~1.1 and Corollary~1.4(i)]{CenB} identified $L^{p_2'}$ as critical in the Zygmund scale. For $p_2=\infty$, $L\log L$ suffices in both cases.

With two $L^1$ factors in $d\ge2$, Cen~\Fullcite[Proposition~2.4(ii)]{CenB} fixed a bounded kernel giving a.e.\ unboundedness along any sequence $0<a_n<b_n<\infty$, $(a_n,b_n)\to(0,\infty)$, for functions chosen afterwards. Which moduli rule out this behavior? We seek a bound in terms of the modulus alone, with no initial operator norm assumed. Let $\omega$ be nondecreasing and subadditive on $[0,2]$, continuous at zero, with $\omega(0)=0<\omega(1)$. Using chordal distance, define
\begin{equation}\label{eq:class}
 \cC_\omega\coloneqq
 \left\{\Omega\in C(\Sph^{md-1},\R):
   \int_{\Sph^{md-1}}\Omega\dd\nu=0,\quad
   |\Omega(\theta)-\Omega(\varphi)|\le\omega(|\theta-\varphi|)\ \text{for all }\theta,\varphi
   \right\}.
\end{equation}
For a nonnegative integer $N$ or $N=\infty$, we measure the accumulated oscillation by
\begin{equation}\label{eq:sum}
 S_N\coloneqq\sum_{j=0}^{N}\omega(2^{-j}),
 \qquad
 S_\infty\eqsim\int_0^1\omega(t)\,\frac{\mathrm dt}{t}.
\end{equation}
The Dini condition is $S_\infty<\infty$. \Tabref{tab:comparison} compares the thresholds.
\begin{table}[!ht]
\centering\small
\caption{Weak endpoints and interior estimates. Here $p_1\le\cdots\le p_m$ and $k$ counts the exponents equal to one. See \eqref{eq:finite} for the radii and \eqref{eq:div} for $I$.}\label{tab:comparison}
\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.10}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}l>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}p{.105\linewidth}>{\raggedright\arraybackslash}p{.143\linewidth}>{\raggedright\arraybackslash}p{.19\linewidth}>{\raggedright\arraybackslash}p{.235\linewidth}@{}}
\toprule
Year & Authors & Operator & Kernel & Exponents & Conclusion\\
\midrule
1996 & Seeger~\Fullcite{Seeger} & $T_\Omega$ & $L\log L$ & $m=p_1=1$ & Weak type $(1,1)$\\[2pt]
2002 & Grafakos--Torres~\Fullcite{GT} & $T$ & H\"older & $k=m$ & Weak $L^{1/m}$ from an initial bound\\[2pt]
2014 & Lu--Zhang~\Fullcite{LZ} & $T$ & Dini & $k=m$ & Weak $L^{1/m}$ from an initial weak bound\\[2pt]
2018 & Dami\'an--Hormozi--Li~\Fullcite{DHL} & $T^*$ & Dini & $k=m=2$ & Weak $L^{1/2}$ from an initial bound\\[2pt]
2018 & Grafakos--He--Honz\'ik~\Fullcite{GHH} & $T_\Omega$ & $L^\infty$ & $m=2$, $1<p_i<\infty$ & Strong $L^p$\\[2pt]
2019 & Grafakos--He--Slav\'ikov\'a~\Fullcite{GHS} & $T_\Omega$ & Odd $L^q$, $1\le q<\infty$ & $k=m=2$ & Failure if\par $2+(2d-1)/q>2d$\\[2pt]
2024 & Grafakos--He--Honz\'ik--Park~\Fullcite{GHHP} & $T_\Omega$ & $L^\infty$ & $1<p_i<\infty$ & Strong $L^p$\\[2pt]
2025 & Park~\Fullcite{Park} & $T_\Omega^*$ & $L^\infty$ & $1<p_i<\infty$ & Strong $L^p$, a.e.\ limit for $(\epsilon,\epsilon^{-1})$\\[2pt]
2026 & Honz\'ik~\Fullcite{Hweak} & $T_\Omega$ & $L^\infty$ & $k\ge2$, $d\ge1$ & Weak type can fail\\[2pt]
2026 & Cen~\Fullcite{Cen}, $d=1$ & All three & $L^\infty$\par $L\log L$ & $1=p_1<p_2<\infty$\par $1=p_1<p_2=\infty$ & Weak $L^p$\par Weak $L^1$\\[2pt]
2026 & Cen~\Fullcite{CenB}, $d\ge2$ & All three & $L^{p_2'}$\par $L\log L$ & $1=p_1<p_2<\infty$\par $1=p_1<p_2=\infty$ & Weak $L^p$\par Weak $L^1$\\[2pt]
2026 & Cen~\Fullcite{CenB}, $d\ge2$ & $T_{\Omega,a_n,b_n}$ & Fixed $L^\infty$ kernel & $k\ge2$ & Unbounded a.e.\ along a given sequence\\
\midrule
\multicolumn{2}{@{}l}{\Thmref{th:main}} & All three & $\cC_\omega$ & $k\ge2$,\par $d(k-1)\ge2$ & Weak type iff Dini.\par Sharp order $S_\infty$\\[2pt]
\multicolumn{2}{@{}l}{\Thmref{th:finite}} & $T_{\Omega,1,2^L}$\par $T_{\Omega,L}^{**}$ & $\cC_{\omega,M}$ & Same range & Order $S_{\min\{L,M\}}$\\[2pt]
\multicolumn{2}{@{}l}{\Thmref{th:div}} & $T_{\Omega,\epsilon}$ & $\cC_\omega$ & $d(|I|-1)\ge2$ & Fixed $\Omega,f$, limit $+\infty$ a.e.\ if $S_\infty=\infty$\\
\bottomrule
\end{tabular*}
\end{table}
\FloatBarrier
The upper bound sums $\omega(2^{-j})$ over scales. To attain this order with one kernel we use the differences $(x-y_i)-(x-y_1)$ as in Honz\'ik~\Fullcite[Section~3]{Hweak}. They eliminate $x$ and give $d(k-1)$ coordinates. Two suffice to distinguish directions.

\subsection{Two questions and main results}\label{subsec:results}
\subsubsection{The Dini criterion at the double and multiple \texorpdfstring{$L^1$}{L1} endpoints}\label{sub:multi}
\emph{Which moduli give uniform weak type? How large is the best constant? When the bound fails, can one kernel force divergence to $+\infty$ a.e.\ on a fixed pair $(f,f)$ with $f\ge0$?}

Write $\norm{\mathcal T}_{\prod_i X_i\to Y}$ for the supremum of $\norm{\mathcal T(\vec f)}_Y$ over $\norm{f_i}_{X_i}\le1$ for every $i$. A finite bound requires the defining integrals or limits to exist a.e.\ for each tuple. The superscript $\mathrm{test}$ restricts each unit ball to $C_c^\infty(\R^d)$.
For each $\mathcal T_\Omega\in\{T_\Omega,T_\Omega^*,T_\Omega^{**}\}$ the best uniform testing constant is
\begin{equation}\label{eq:test}
 C_\omega(\mathcal T)\coloneqq
 \sup_{\Omega\in\cC_\omega}
 \norm{\mathcal T_\Omega}^{\mathrm{test}}_{\prod_{i=1}^m L^{p_i}(\R^d)\to L^{p,\infty}(\R^d)} .
\end{equation}

\begin{theorem}\label{th:main}
Assume \eqref{eq:p} and $d(k-1)\ge2$.
For each of the three operators, $C_\omega(\mathcal T)<\infty$ if and only if $\omega$ is Dini. More precisely,
\begin{equation}\label{eq:main}
 C_\omega(\mathcal T)\eqsim_{m,d} S_\infty\eqsim_{m,d}\int_0^1\omega(t)\,\frac{\mathrm dt}{t}.
\end{equation}
This includes $p_1=p_2=1$ in $d\ge2$ and $k\ge3$ on the line. The same comparison holds separately for odd kernels and for even kernels invariant under all block permutations.
In each class, requiring a finite testing bound for every kernel gives the same criterion.
For Dini $\omega$ the supremum of the full operator quasi-norms has the same order, even if some $p_i=\infty$.
\end{theorem}

\begin{remark}[The quantifier on the kernel]\label{rem:class}
Assume \eqref{eq:p}, $d(k-1)\ge2$, and $S_\infty=\infty$. Each symmetry class contains a kernel for which all three testing quasi-norms are infinite. Yet $\cC_\omega$ also contains Lipschitz kernels, including small multiples of coordinate functions.
\end{remark}

For an integer $L\ge1$, let the radii vary over annuli of ratio at most $2^L$ and write
\begin{equation}\label{eq:restricted}
 T_{\Omega,L}^{**}\coloneqq
 \sup_{\substack{0<a<b<\infty\\ b/a\le 2^L}}|T_{\Omega,a,b}|,
 \qquad T_{\Omega,\infty}^{**}\coloneqq T_\Omega^{**}.
\end{equation}
\Needspace{12\baselineskip}
A Lipschitz bound limits the contribution of small scales. For a nonnegative integer $M$, let
\[
 \cC_{\omega,M}\coloneqq
 \{\Omega\in\cC_\omega:\Lip(\Omega)\le2^M\omega(1)\},
 \qquad \cC_{\omega,\infty}\coloneqq\cC_\omega .
\]

Here $\Lip$ denotes the Lipschitz seminorm for chordal distance.

\begin{theorem}\label{th:finite}
Assume \eqref{eq:p} and $d(k-1)\ge2$. Let $L\ge1$ be an integer and $M$ a nonnegative integer or $\infty$.
For $\mathcal T_\Omega=T_{\Omega,1,2^L}$ or $T_{\Omega,L}^{**}$,
\begin{equation}\label{eq:finite}
 \sup_{\Omega\in\cC_{\omega,M}}
 \norm{\mathcal T_\Omega}^{\mathrm{test}}_{\prod_{i=1}^m L^{p_i}\to L^{p,\infty}}
 \eqsim_{m,d}S_{\min\{L,M\}}=\sum_{j=0}^{\min\{L,M\}}\omega(2^{-j}).
\end{equation}
The same order holds on the full product of Lebesgue spaces and under either symmetry restriction in \Thmref{th:main}.
For each $M$, one even permutation-invariant kernel gives the lower bound for all $L$ and all tuples satisfying \eqref{eq:p} and $d(k-1)\ge2$.
\end{theorem}

\begin{remark}[Growth on a single annulus]\label{rem:ann}
The fixed annulus $1<|\vec y|<2^L$ already gives the optimal order of the maximal bound in \eqref{eq:restricted}.
Let $C$ denote the supremum in \eqref{eq:finite}. If $\omega(t)\eqsim_\alpha(\log(e/t))^{-\alpha}$ on $(0,1]$ and $N=\min\{L,M\}$, then
\begin{equation}\label{eq:log}
 C\eqsim_{m,d,\alpha}
 \begin{cases}
   (1+N)^{1-\alpha},&0<\alpha<1,\\
   \log(2+N),&\alpha=1,\\
   1,&\alpha>1.
 \end{cases}
\end{equation}
At $\alpha=1$ the bound grows like $\log(2+L)$ for $L\le M$ and stays of order $\log(2+M)$ for $L\ge M$.
\end{remark}

The tests in \Thmref{th:finite} may vary with $L$. For fixed functions the key is to bound the loss when the inner radius stops inside an annulus.

\begin{theorem}\label{th:div}
Assume $d(m-1)\ge2$ and $S_\infty=\infty$.
There exist an even permutation-invariant $\Omega\in\cC_\omega$ and a nonnegative $f\in L^1(\R^d)$ such that for every $I\subseteq\{1,\ldots,m\}$ with $d(|I|-1)\ge2$,
\begin{equation}\label{eq:div}
 \lim_{\epsilon\downarrow0}T_{\Omega,\epsilon}(\vec f)(x)=+\infty
 \quad\text{for almost every }x\in\R^d,\qquad
 f_i(x)=\begin{cases}f(x),&i\in I,\\ e^{-|x|^2},&i\notin I.\end{cases}
\end{equation}
The exceptional set can be chosen independently of $I$.
For divergence to $+\infty$ almost everywhere on a prescribed bounded ball, one can take $f$ compactly supported and replace the Gaussian by a smooth compactly supported function equal to one there.
\end{theorem}

\begin{remark}[Fixed functions]\label{rem:fixed}
For $d\ge2$ and $p_1=p_2=1$, Cen~\Fullcite[Theorem~1.9 and Proposition~2.4(ii)]{CenB} fixed a bounded even permutation-invariant kernel. For each sequence $0<a_n<b_n<\infty$ with $(a_n,b_n)\to(0,\infty)$, suitable functions give $\limsup_n|T_{\Omega,a_n,b_n}(\vec f)|=\infty$ a.e.
In \Thmref{th:div} the modulus is prescribed and the functions are fixed before the radii. For $m=2$,
\[
 \lim_{\epsilon\downarrow0}T_{\Omega,\epsilon}(f,f)(x)=+\infty
 \quad\text{for almost every }x\in\R^d.
\]
For mixed exponents take $I=\{i:p_i=1\}$ in \eqref{eq:div}. The Gaussian belongs to every remaining space, including $L^\infty$.
For $d(k-1)\ge2$ and $S_\infty=\infty$, the odd kernel $\widetilde\Omega_\infty$ in \Propref{prop:odd} gives a principal value defined everywhere on a smooth tuple but of infinite weak $L^p$ quasi-norm.
\end{remark}

\begin{corollary}\label{cor:conv}
Assume \eqref{eq:p} and $d(k-1)\ge2$. Then $S_\infty<\infty$ if and only if for all $\Omega\in\cC_\omega$ and $f_i\in L^{p_i}(\R^d)$ both limits below exist, are finite and agree almost everywhere.
\begin{equation}\label{eq:joint}
 \lim_{\substack{a\downarrow0\\b\uparrow\infty}}T_{\Omega,a,b}(\vec f)(x)
 =\lim_{\epsilon\downarrow0}T_{\Omega,\epsilon}(\vec f)(x)
 =T_\Omega(\vec f)(x).
\end{equation}
The radii vary independently. Fix any sequence $0<a_n<b_n<\infty$ with $(a_n,b_n)\to(0,\infty)$. It suffices to require $\sup_n|T_{\Omega,a_n,b_n}(\vec f)|<\infty$ almost everywhere for all such $\Omega$ and $\vec f$.
\end{corollary}

\Needspace{10\baselineskip}
With the functions in \eqref{eq:div} fixed, varying the kernel gives oscillation of both signs.

\begin{corollary}\label{cor:osc}
Under the assumptions of \Thmref{th:div}, fix the function $f$ furnished there and prescribe a countable family of sequences $0<a_n<b_n\le\infty$ with $(a_n,b_n)\to(0,\infty)$.
In $\cC_\omega$ and separately in its even permutation-invariant subclass, with the uniform metric, there is a dense $G_\delta$ set of kernels for which
\begin{equation}\label{eq:osc}
 \limsup_{n\to\infty} T_{\Omega,a_n,b_n}(\vec f)(x)=+\infty,\qquad
 \liminf_{n\to\infty} T_{\Omega,a_n,b_n}(\vec f)(x)=-\infty
\end{equation}
almost everywhere, simultaneously for every prescribed sequence and every $I$ in \eqref{eq:div}, with the corresponding functions $f_i$.
The dense $G_\delta$ set may depend on the family of sequences.
\end{corollary}

\Needspace{9\baselineskip}
\subsubsection{Exactly two \texorpdfstring{$L^1$}{L1} factors on the line}\label{sub:line}
The only case of \eqref{eq:p} outside \Thmref{th:main} is $d=1$, $k=2$. The direction of a nonzero difference on the line records only its sign.
\emph{Which prescribed moduli still guarantee weak type on the line?}

By \Propref{prop:upper}, Dini continuity suffices for all three operators. Honz\'ik~\Fullcite[Section~4]{Hweak} rules out boundedness of the kernel alone as a sufficient hypothesis.
For the bilinear problem consider
\[
 B_0(\omega)\coloneqq\omega(1)+V_0(\omega)^{1/2}+\mathfrak R(\omega).
\]
The integral in \eqref{eq:line-V} measures the size across scales. The sum in \eqref{eq:line-A} measures the frequency of large values within groups of scales. By \Lemref{lem:sep} the first can be finite while the second diverges.

For $d=1$ and $k=2$, two estimates in the author's unpublished notes\footnote{\emph{Endpoint estimates on the line}, Sections 1 and 2, supplementary research notes. The proofs below are independent of both estimates.} remain unverified here. The notes propose the sufficient condition
\[
 \omega(t)\lesssim(\log(1/t))^{-1/2}(\log\log(1/t))^{-\beta}
 \quad\text{near zero for some }\beta>1/2,
\]
and the necessary condition $B_0(\omega)<\infty$ for uniform weak type of each operator. For $m=2$ we ask whether $B_0$ gives the following upper bound.

\begin{problem}[The bilinear endpoint on the line]\label{prob:line}
Let $d=1$ and $m=2$. For every modulus $\omega$ with $B_0(\omega)<\infty$,
\[
 \sup_{\Omega\in\cC_\omega}
 \norm{T_\Omega^{**}}_{L^1(\R)\times L^1(\R)\to L^{1/2,\infty}(\R)}
 \lesssim B_0(\omega).
\]
\end{problem}

\begin{remark}[Scope of the conjecture]\label{rem:line}
The conjecture allows slower decay than the condition recorded in the notes. Take $\omega(t)=(\log\log(1/t))^{-2}$ for $0<t\le e^{-4}$ and continue it constantly to the right. This modulus is concave. Then $S_\infty=\infty$, yet $B_0(\omega)<\infty$. Indeed $\omega(\exp(-\exp u))=u^{-2}$ for large $u$. Thus the integrand in \eqref{eq:line-V} is $u^{-3}$ and the sequence in \eqref{eq:line-A} is summable. By \Thmref{th:main} uniform weak type fails in higher dimensions. The bound on the line remains open.

Following the restricted weak-type principle of Grafakos and Masty\l{}o~\Fullcite{GM}, \Propref{prop:line} gives an equivalent test.
The test in \eqref{eq:disjoint} uses two disjoint finite sets of integers of equal cardinality. For data at level $J$, the inner radius starts at $L_J$. Any replacement $R_J$ giving a uniform estimate must satisfy $\log(2R_J)\gtrsim\log L_J$ for large $J$. Whether $L_J$ suffices remains open.
\end{remark}
\subsection{Organization}\label{subsec:organization}
\Secref{sec:proofs} derives the results of \hyperref[sub:multi]{Subsection~\ref*{sub:multi}} from the first four propositions.
\Secref{sec:upper} gives the upper bounds. \Secref{sec:grid} and \Secref{sec:odd} give matching lower bounds for even and odd kernels, respectively.
\Secref{sec:div} uses the even kernel and the partial annulus estimates of \Secref{sec:grid} to prove divergence for fixed functions.
\Secref{sec:line} proves the reductions in \Propref{prop:line} for \Probref{prob:line}.
\subsection{Notation}\label{subsec:notation}
\begin{itemize}[leftmargin=1.35em,itemsep=2pt,topsep=2pt]
\item \emph{Measures.} In polar coordinates
$\dd\vec y/|{\vec y}|^{md}=|\Sph^{md-1}|\dd\nu(\theta)\dd r/r$ for ${\vec y}=r\theta$, $r>0$.
For a cube $Q$, $u_Q\coloneqq\av_Q u(x)\dd x$ denotes its average.
\item \emph{Weak norms.} We use $\norm{u}_{p,\infty}\coloneqq \sup_{\lambda>0}\lambda|\{x:|u(x)|>\lambda\}|^{1/p}$.
We set $1/\infty=0$.
Here $L\log L$ uses $t\log(e+t)$ and $p_i^\prime$ denotes the conjugate of $p_i>1$.
\item \emph{Constants.} The notation $A\eqsim B$ means $A\lesssim B\lesssim A$.
Unless specified, constants depend only on $m,d$.
\end{itemize}

\clearpage
\section{Proofs of the main results}\label{sec:proofs}
\subsection{Auxiliary propositions}
The upper bounds in \Thmref{th:main} and \Thmref{th:finite} follow from \Propref{prop:upper}. For the converse, \Propref{prop:grid} supplies the even kernel and \Propref{prop:odd} the odd kernel.
The even kernel also enters \Propref{prop:div}, which yields \Thmref{th:div} and the necessity in \Corref{cor:conv}. Together with the convergence part of \Propref{prop:upper} it gives \Corref{cor:osc}.
For the discrete operator \eqref{eq:lattice}, the bounds in \Propref{prop:upper} and \Propref{prop:grid} imply \Thmref{th:lattice}. Only \Propref{prop:line} addresses the proposed estimate on the line.

Throughout this section $L$ is a positive integer or $\infty$ and $M$ is a nonnegative integer or $\infty$. We use \eqref{eq:p} unless otherwise indicated.

\begin{proposition}\label{prop:upper}
For $\Omega\in\cC_{\omega,M}$,
\begin{equation}\label{eq:upper}
 \norm{T_{\Omega,L}^{**}}_{\prod_{i=1}^m L^{p_i}(\R^d)\to L^{p,\infty}(\R^d)}
 \lesssim_{m,d} S_{\min\{L,M\}} .
\end{equation}
If $S_\infty<\infty$, then \eqref{eq:joint} holds for every $f_i\in L^{p_i}(\R^d)$, with absolute convergence at infinity for every positive inner radius.
The upper bound in \eqref{eq:latbound} holds with $C\lesssim S_{\min(L,M)}$.
\end{proposition}

Write $h=2$ for $d\ge2$ and $h=3$ for $d=1$. Thus $d(k-1)\ge2$ precisely when $k\ge h$.

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:grid}
For every $m\ge2$, $d\ge1$ and each $M$ there exists an even permutation-invariant $\Omega_M\in\cC_{\omega,M}$ with the following properties.
If $k\ge h$, then for each positive integer $L$ there are nonzero nonnegative $f_i\in C_c^\infty(\R^d)$ such that
\begin{equation}\label{eq:lower}
 \norm{T_{\Omega_M,1,2^L}(\vec f)}_{p,\infty}
 \gtrsim S_{\min\{L,M\}}\prod_{i=1}^m\norm{f_i}_{p_i}.
\end{equation}
Still assuming $k\ge h$, for each $0<A_0<\infty$ with $A_0\le S_M$ there are likewise nonzero nonnegative $g_i\in C_c^\infty(\R^d)$ with
\begin{equation}\label{eq:lower-pv}
 \norm{T_{\Omega_M}(\vec g)}_{p,\infty}
 \gtrsim A_0\prod_{i=1}^m\norm{g_i}_{p_i}.
\end{equation}
For each positive integer $L$ and all tuples \eqref{eq:p}, including $d=1$ and $k=2$, there are nonempty finite $F_i\subseteq\Z^d$ such that
\begin{equation}\label{eq:latlower}
 \|T^{\Z}_{\Omega_M,1,2^L}(\one_{F_1},\ldots,\one_{F_m})\|_{\ell^{p,\infty}}
 \gtrsim S_{\min(L,M)}\prod_{i=1}^m(\#F_i)^{1/p_i}.
\end{equation}
For $d=1$ and $m=2$ one can take $F_1\cap F_2=\varnothing$ and $\#F_1=\#F_2$.
\end{proposition}

\begin{proposition}\label{prop:odd}
Assume $k\ge h$ and fix $h$ positions with $p_i=1$. For every $M$ as in \Propref{prop:grid}, \eqref{eq:lower} and \eqref{eq:lower-pv} hold with $\Omega_M$ replaced by an odd kernel $\widetilde\Omega_M\in\cC_{\omega,M}$ which may depend on these positions but is independent of the other exponents and of $L$.
If $S_\infty=\infty$, then for each such $\vec p$ there also exist nonnegative smooth $f_i\in L^{p_i}(\R^d)$ for which $T_{\widetilde\Omega_\infty}(\vec f)$ exists everywhere and has infinite weak $L^p$ quasi-norm.
\end{proposition}

\begin{proposition}\label{prop:div}
Let $h=2$ if $d\ge2$ and $h=3$ if $d=1$. Assume $m\ge h$ and $S_\infty=\infty$. For the kernel $\Omega_\infty$ in \Propref{prop:grid} there is a nonnegative $F\in L^1_{\mathrm{loc}}(\R^d)$ with the following property.
For any nonnegative Schwartz function $\psi$, one has $\psi F\in L^1(\R^d)$ and, simultaneously for $|I|\ge h$,
\begin{equation}\label{eq:localdiv}
 \lim_{\epsilon\downarrow0}T_{\Omega_\infty,\epsilon}(\vec f)(x)=+\infty
 \quad\text{for almost every }x\in\{\psi>0\},\qquad
 f_i\coloneqq\begin{cases}\psi F,&i\in I,\\ \psi,&i\notin I.\end{cases}
\end{equation}
\end{proposition}

In \Propref{prop:line} and its preparation, let $d=1$ and $m=2$.
The bound proposed in \Probref{prob:line} measures the decay of $\omega$ at widely separated scales.
Write $W(u)\coloneqq\omega(\exp(-\exp u))$ for $u\ge1$, $s_j\coloneqq2^j$ for $j\ge0$,
and $T_0\coloneqq 10$, $T_{\ell+1}\coloneqq\exp T_\ell$ for $\ell\ge0$. For a nonnegative sequence $c$ let
$c^*_{\ell,n}$ be its decreasing rearrangement on
$\{j:T_\ell\le s_j<T_{\ell+1}\}$, extended by zero. Define
\begin{align}
 V_0(\omega)&\coloneqq \int_1^\infty u W(u)^2\dd u
 =\int_0^{\exp(-e)}\omega(t)^2
          \frac{\log\log(1/t)}{t\log(1/t)}\dd t,\label{eq:line-V}\\
 \mathcal A(c)&\coloneqq \sum_{\ell\ge0}\sup_{n\ge1}\log(1+n)c^*_{\ell,n},\qquad
 \mathfrak R(\omega)\coloneqq\mathcal A\big((s_j W(s_j))_{j\ge0}\big),\label{eq:line-A}\\
 B_0(\omega)&\coloneqq \omega(1)+V_0(\omega)^{1/2}+\mathfrak R(\omega).\notag
\end{align}
\Lemref{lem:sep} separates the two conditions in $B_0$.
For example, if $\omega(t)\eqsim 1/\log(e/t)$ on $(0,1]$, then $S_\infty=\infty$ but $B_0(\omega)<\infty$.
Indeed $W(u)\lesssim e^{-u}$ and $\mathcal A(c)\le\sum_{j\ge0}c_j$ for $c_j\ge0$.

For a bounded mean-zero function $P$ on the circle, write
$\mathcal W(P)\coloneqq\norm{T_P^{**}}_{L^1(\R)\times L^1(\R)\to L^{1/2,\infty}(\R)}$
for the full operator quasi-norm.
Write $M_j\coloneqq 2^{s_j}$.
Set $L_j\coloneqq2^{M_j^2}$. To obtain a finite choice of functions at scale $j$, divide the circle into $L_j^2$ equal arcs starting at angle zero.
At successive vertices prescribe the values $b_r/L_j$, where the indices are cyclic and
\[
 b_r\in\Z,\qquad |b_r|\le L_j,\qquad |b_{r+1}-b_r|\le8 .
\]
Linear interpolation in the angle followed by subtraction of the circular mean gives a finite family $\mathcal P_j$.
\Needspace{10\baselineskip}
\begin{proposition}\label{prop:line}
The following three assertions are equivalent, with absolute constants.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For every modulus with $B_0(\omega)<\infty$,
$\sup_{\Omega\in\cC_\omega}\mathcal W(\Omega)\lesssim B_0(\omega)$.
\item Let $a_0,\ldots,a_J\ge0$ and let $P_0,\ldots,P_J$ be real mean-zero Lipschitz functions on the circle. Suppose that for each $0\le j\le J$
\begin{equation}\label{eq:line-block}
 \norm{P_j}_\infty\le1,\quad \Lip(P_j)\le L_j,\quad
 Q_j'=P_j,\quad \norm{Q_j}_{L^1(0,2\pi)}\le 2^{-M_j/4}
\end{equation}
for a periodic primitive $Q_j$ in the angle variable. Extending the coefficients by zero, we have
\begin{equation}\label{eq:target}
 \mathcal W\left(\sum_{j=0}^J a_jP_j\right)
 \lesssim \norm{(s_ja_j)_j}_{\ell^2}+\mathcal A((s_ja_j)_j).
\end{equation}
\item For each nonzero finite sum $P=\sum_{j=0}^J a_jP_j$ with rational $a_j\ge0$, $a_J>0$, and $P_j\in\mathcal P_j$, every pair of disjoint finite sets $E,F\subseteq\Z$ with $\#E=\#F=N$ satisfies
\begin{equation}\label{eq:disjoint}
 \left\|\sup_{\substack{a,b\in\mathbb N\\L_J\le a<b}}|T^{\Z}_{P,a,b}(\one_E,\one_F)|\right\|_{\ell^{1/2,\infty}}
 \lesssim N^2\big(\norm{(s_ja_j)_j}_{\ell^2}+\mathcal A((s_ja_j)_j)\big).
\end{equation}
\end{enumerate}
If \eqref{eq:disjoint} holds with integers $R_J\ge1$ in place of $L_J$ uniformly over $J$, $P_J\in\mathcal P_J$ and the test sets, even just for $a_J=1$ and all other coefficients zero, then $\log(2R_J)\gtrsim\log L_J$ for all sufficiently large $J$. In particular $R_J=1$ fails.
\end{proposition}

\Needspace{12\baselineskip}
\subsection[Proofs of Theorem~\ref*{th:main} and Theorem~\ref*{th:finite}]{\texorpdfstring{Proofs of \Thmref{th:main} and \Thmref{th:finite}}{Proofs of Theorem~\ref*{th:main} and Theorem~\ref*{th:finite}}}
The maximal truncation controls both upper bounds. For the reverse bounds we test the principal value in \eqref{eq:main} and a single annulus in \eqref{eq:finite}.

\begin{proof}[Proof of \Thmref{th:main}]
If $S_\infty<\infty$, \Propref{prop:upper} with $L=M=\infty$ gives \eqref{eq:joint}. By \eqref{eq:order} and \eqref{eq:test},
\[
 C_\omega(\mathcal T)
 \le \sup_{\Omega\in\cC_\omega}
 \norm{\mathcal T_\Omega}_{\prod_i L^{p_i}\to L^{p,\infty}}
 \le \sup_{\Omega\in\cC_\omega}
 \norm{T_\Omega^{**}}_{\prod_i L^{p_i}\to L^{p,\infty}}
 \lesssim_{m,d} S_\infty .
\]
This proves sufficiency on the full product, including all $L^\infty$ positions.
For necessity, \Propref{prop:grid} and \Propref{prop:odd} give one kernel in each subclass for which \eqref{eq:lower-pv} holds with $M=\infty$ and every finite $A_0\le S_\infty$.
The tests may depend on $A_0$, but the kernel does not. On these tests \eqref{eq:order} gives, for each of the three operators,
\[
 C_\omega(\mathcal T)\gtrsim \sup\{A_0:0<A_0<\infty,\ A_0\le S_\infty\}=S_\infty .
\]
When $S_\infty=\infty$, the testing quasi-norm is infinite for this fixed kernel. Otherwise the two bounds and \eqref{eq:sum} give \eqref{eq:main}.
\end{proof}

\Needspace{6\baselineskip}

\begin{proof}[Proof of \Thmref{th:finite}]
By \eqref{eq:restricted} and \Propref{prop:upper}, both operators in \eqref{eq:finite} satisfy
\[
 \sup_{\Omega\in\cC_{\omega,M}}
 \norm{\mathcal T_\Omega}_{\prod_i L^{p_i}\to L^{p,\infty}}
 \le \sup_{\Omega\in\cC_{\omega,M}}
 \norm{T_{\Omega,L}^{**}}_{\prod_i L^{p_i}\to L^{p,\infty}}
 \lesssim_{m,d} S_{\min\{L,M\}} .
\]
For each $M$, \Propref{prop:grid} and \Propref{prop:odd} give fixed kernels in the respective classes.
On the tests in \eqref{eq:lower}, for every finite $L$,
\[
 \norm{\mathcal T_\Omega}^{\mathrm{test}}_{\prod_i L^{p_i}\to L^{p,\infty}}
 \ge\frac{\norm{T_{\Omega,1,2^L}(\vec f)}_{p,\infty}}
                 {\prod_{i=1}^m\norm{f_i}_{p_i}}\gtrsim_{m,d} S_{\min\{L,M\}} .
\]
Thus the single annulus gives the lower bound in \eqref{eq:finite} for both operators in each class.
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proofs of Theorem~\ref*{th:div}, Corollary~\ref*{cor:conv}, and Corollary~\ref*{cor:osc}]{\texorpdfstring{Proofs of \Thmref{th:div}, \Corref{cor:conv}, and \Corref{cor:osc}}{Proofs of Theorem~\ref*{th:div}, Corollary~\ref*{cor:conv}, and Corollary~\ref*{cor:osc}}}
The functions in \eqref{eq:localdiv} give divergence for one kernel and, by perturbation, oscillation for a dense set of kernels.

\begin{proof}[Proof of \Thmref{th:div}]
Since $d(|I|-1)\ge2$ is equivalent to $|I|\ge h$, \Propref{prop:div} with $\psi(x)=e^{-|x|^2}$ gives \eqref{eq:div} for the same $f=\psi F$ and the same $\Omega_\infty$ for all such $I$. For the local assertion a nonnegative $\psi\in C_c^\infty(\R^d)$ equal to one on the prescribed ball gives $f=\psi F\in L^1$ with compact support.
\end{proof}

\Needspace{6\baselineskip}

\begin{proof}[Proof of \Corref{cor:conv}]
Sufficiency follows from \Propref{prop:upper}. If $S_\infty=\infty$, \Thmref{th:div} gives \eqref{eq:div} with $I=\{i:p_i=1\}$. Each remaining factor is the Gaussian, which belongs to both $L^1$ and $L^{p_i}$ even for $p_i=\infty$. Thus
\[
 |T_{\Omega,a_n}(\vec f)(x)-T_{\Omega,a_n,b_n}(\vec f)(x)|
 \le b_n^{-md}\norm\Omega_\infty\prod_{i=1}^m\norm{f_i}_1\longrightarrow0 .
\]
Consequently, even along the prescribed sequence the truncations tend to $+\infty$ almost everywhere.
\end{proof}

\Needspace{6\baselineskip}

\begin{proof}[Proof of \Corref{cor:osc}]
Let $X$ be $\cC_\omega$ or its even permutation-invariant subclass. Both are closed in $C(\Sph^{md-1},\R)$ and hence complete.
Smooth kernels are dense in $X$. An approximate identity of smooth probability densities on $SO(md)$ preserves \eqref{eq:zero}, evenness and the modulus, since rotations are isometries.
In the symmetric class we also average over block permutations. Starting at any $\Omega\in X$ we thus obtain smooth kernels in $X$ converging uniformly to $\Omega$.

Fix one prescribed sequence and one set $I$ in \eqref{eq:div}. For the corresponding functions write $U_n(\Omega)(x)\coloneqq T_{\Omega,a_n,b_n}(\vec f)(x)$.
For $\sigma\in\{-1,1\}$ and integers $r,N\ge1$, let
\[
 E_{\sigma,r,N}\coloneqq
 \left\{\Omega\in X:
 \left|\left\{x\in B(0,r):\sup_{n\ge N}\sigma U_n(\Omega)(x)>r\right\}\right|
 >|B(0,r)|-2^{-r}\right\}.
\]
These sets are open by Fatou's lemma, since
\[
 \norm{U_n(\Omega)-U_n(\Omega')}_\infty
 \le a_n^{-md}\norm{\Omega-\Omega'}_\infty\prod_{i=1}^m\norm{f_i}_1 .
\]
Let $\Omega_+$ be the kernel in \Thmref{th:div}. For smooth $\Omega_0\in X$ and $0<t<1$, convexity and sign symmetry give
\[
 \Omega_t\coloneqq(1-t)\Omega_0+\sigma t\Omega_+\in X,\qquad
 \sigma U_n(\Omega_t)=\sigma(1-t)U_n(\Omega_0)+tU_n(\Omega_+)\longrightarrow+\infty
 \quad\text{a.e.}
\]
All factors are integrable. Thus \Propref{prop:upper} with every $p_i=1$ and modulus $s\mapsto(1+\Lip(\Omega_0))s$ gives a finite limit for $U_n(\Omega_0)$. For $\Omega_+$, \eqref{eq:div} and the tail bound in the proof of \Corref{cor:conv} give divergence. The tail error is zero if $b_n=\infty$.
Letting $t\downarrow0$ proves density. By Baire's theorem the intersection over $\sigma,r,N,I$ and the prescribed sequences is a dense $G_\delta$.
For each kernel in this intersection, and fixed $\sigma,N,I$ and sequence, we have
\[
 \sum_{r\ge1}\left|\left\{x\in B(0,r):\sup_{n\ge N}\sigma U_n(\Omega)(x)\le r\right\}\right|
 \le\sum_{r\ge1}2^{-r}<\infty .
\]
Almost every $x$ belongs to all sufficiently large balls and to only finitely many of these exceptional sets. Thus $\sup_{n\ge N}\sigma U_n(\Omega)=\infty$ almost everywhere. A countable intersection over the remaining choices gives \eqref{eq:osc}.
\end{proof}

\Needspace{7\baselineskip}
\subsection[Proof of Theorem~\ref*{th:lattice}]{\texorpdfstring{Proof of \Thmref{th:lattice}}{Proof of Theorem~\ref*{th:lattice}}}
\label{sec:appproof}
\begin{proof}
The discrete part of \Propref{prop:upper} gives the upper bound, and \eqref{eq:latlower} gives the reverse bound with the stated indicator tests.
For $M=\infty$ and fixed functions, the truncated suprema increase to the supremum over all integer radii as $L\to\infty$.
If $S_\infty<\infty$, monotone convergence of their distribution functions gives the unrestricted estimate.
If $S_\infty=\infty$, the kernel $\Omega_\infty$ in \Propref{prop:grid} is fixed while $S_L\to\infty$ in \eqref{eq:latlower}.
\end{proof}

\Needspace{10\baselineskip}

\section[Proof of Proposition~\ref*{prop:upper}]{\texorpdfstring{Proof of \Propref{prop:upper}}{Proof of Proposition~\ref*{prop:upper}}}\label{sec:upper}
We prove \Propref{prop:upper} first for arbitrary radii and then for a finite range of ratios.
\Lemref{lem:interior} gives the initial principal value estimate for \Lemref{lem:up-bounded}, which controls the bounded parts of the functions in \Lemref{lem:up-endpoint}.
After treating both moving boundaries in \Lemref{lem:up-endpoint}, we approximate the kernel at the scale of the prescribed ratio. The comparison in \Lemref{lem:cells} transfers the resulting upper bound to counting measure.

Let $\cM$ be the uncentered Hardy--Littlewood maximal operator over cubes and $\cM_r u\coloneqq(\cM(|u|^r))^{1/r}$. For a continuous mean-zero $\Omega$ on $\Sph^{md-1}$ write
\[
 \eta(t)\coloneqq\sup_{\substack{\theta,\varphi\in\Sph^{md-1}\\|\theta-\varphi|\le t}}
 |\Omega(\theta)-\Omega(\varphi)|,\qquad
 B=B(\Omega)\coloneqq\norm{\Omega}_\infty+\sum_{j\ge0}\eta(2^{-j}).
\]
All finite annular integrals of locally integrable factors are absolutely convergent and continuous in the two positive radii. Thus the suprema in \eqref{eq:ops} for $T_\Omega^{**}$ and in \eqref{eq:restricted} may be taken over rational radii.

\begin{lemma}\label{lem:interior}
If $B<\infty$, then
\begin{equation}\label{eq:up-interior}
 \norm{T_\Omega}^{\mathrm{test}}_{(L^{2m})^m\to L^2}\lesssim B .
\end{equation}
\end{lemma}
\begin{lemma}\label{lem:up-bounded}
If $B<\infty$, then
\begin{equation}\label{eq:up-bounded}
 \norm{T_\Omega^{**}}_{L^{4m}\times (L^\infty)^{m-1}\to L^{4m}}\lesssim B .
\end{equation}
The finite exponent may occur in any position.
\end{lemma}
\begin{lemma}\label{lem:up-endpoint}
Let $B<\infty$, $p_1=1$, $1\le p_i\le\infty$ for $2\le i\le m$, and $1/p=\sum_{i=1}^m1/p_i$. Then
\begin{equation}\label{eq:up-endpoint}
 \norm{T_\Omega^{**}}_{\prod_{i=1}^m L^{p_i}\to L^{p,\infty}}\lesssim_{m,d} B .
\end{equation}
\end{lemma}

For a sequence $f$ on $\Z^d$, let $\widetilde f$ equal $f(z)$ on $Q_z\coloneqq z+[-1/2,1/2)^d$.
Since $|Q_z|=1$, $f$ and $\widetilde f$ have the same distribution function. We extend tuples componentwise.

\begin{lemma}\label{lem:cells}
Let $R\ge1$, $L\in\mathbb N\cup\{\infty\}$, and $x\in Q_z$. For the modulus $\eta$ of $\Omega$,
\begin{align}
 &\sup_{\substack{R\le a<b,\ a,b\in\mathbb N\\b/a\le2^L}}
 |T^{\Z}_{\Omega,a,b}(\vec f)(z)-T_{\Omega,a,b}(\widetilde{\vec f})(x)|\notag\\
 &\qquad\lesssim\left(\norm\Omega_\infty+
    \sum_{j=0}^{L}\eta(2^{-j}/R)\right)
    \prod_{i=1}^m\cM(\widetilde f_i)(x).
 \label{eq:cells}
\end{align}
For Lipschitz $\Omega$ the parenthetical factor is at most $\norm\Omega_\infty+2\Lip(\Omega)/R$.
\end{lemma}

\Needspace{6\baselineskip}
\begin{proof}[Proof of \Propref{prop:upper}]
After permuting the blocks we may assume $p_1=1$. The error in both the continuous and the discrete estimates is controlled by
\begin{equation}\label{eq:maxprod}
 \left\|\prod_{i=1}^m\cM u_i\right\|_{p,\infty}
 \lesssim_{m,d}\prod_{i=1}^m\norm{u_i}_{p_i}.
\end{equation}
Indeed, if $\norm{u_i}_{p_i}=1$ and $\lambda>0$, Jensen's inequality and weak type $(1,1)$ give
\[
 \left|\left\{\prod_{i=1}^m\cM u_i>\lambda\right\}\right|
 \le\sum_{i:\,p_i<\infty}\big|\{\cM(|u_i|^{p_i})>\lambda^p\}\big|
 \lesssim_{m,d}\lambda^{-p}.
\]
Here $\cM u_i\le1$ for $p_i=\infty$, and $1/p\le m$ makes the constant uniform after taking the $1/p$ power. We likewise control sums of two functions in weak $L^p$ by taking the union of their level sets at half height.

\emph{The continuous bound.} For $\Omega\in\cC_{\omega,M}$, \eqref{eq:zero} gives $\norm{\Omega}_\infty\le\omega(2)\le 2\omega(1)$.
When $M\le L$ and $M<\infty$,
\[
 B\le 2\omega(1)+S_M+\omega(1)\sum_{j>M}2^{M-j}\lesssim S_M .
\]
For $L=M=\infty$ we have $B\le2\omega(1)+S_\infty$. Thus \eqref{eq:up-endpoint} implies \eqref{eq:upper} for $M\le L$ whenever the right-hand side is finite.

Now let $L<M$ and $\delta\coloneqq2^{-L}$. Define
\[
 U(\theta)\coloneqq\inf_{\varphi\in\Sph^{md-1}}
    \big(\Omega(\varphi)+\delta^{-1}\omega(1)|\theta-\varphi|\big),
 \qquad \Omega_0\coloneqq U-\int_{\Sph^{md-1}}U\dd\nu .
\]
Since $\omega(t)\le(1+t/\delta)\omega(\delta)$ by subadditivity and $\omega(\delta)\le\omega(1)$, we have $0\le\Omega-U\le\omega(\delta)$.
The infimum preserves the common Lipschitz bound. Consequently
\begin{align*}
 \norm{\Omega-\Omega_0}_\infty&\le2\omega(\delta),\qquad
 \Lip(\Omega_0)\le2^L\omega(1),\\
 B(\Omega_0)&\lesssim\omega(1)+\sum_{j=0}^L\big(\omega(2^{-j})+4\omega(\delta)\big)
 +\omega(1)\sum_{j>L}2^{L-j}\lesssim S_L .
\end{align*}
Each annulus with $b/a\le2^L$ is a union of at most $L$ annuli of ratio at most two, up to null sets. Hence
\begin{align*}
 T_{\Omega-\Omega_0,L}^{**}(\vec f)(x)
 &\lesssim L\omega(\delta)\sup_{r>0}r^{-md}
    \prod_{i=1}^m\int_{|y|\le2r}|f_i(x-y)|\dd y
 \lesssim S_L\prod_{i=1}^m\cM f_i(x).
\end{align*}
Combining \eqref{eq:up-endpoint} for $\Omega_0$ with \eqref{eq:maxprod} proves \eqref{eq:upper} for $L<M$.

\emph{Counting measure.} For $R=1$ the coefficient in \eqref{eq:cells} satisfies
\[
 \norm\Omega_\infty+\sum_{j=0}^L\eta(2^{-j})
 \lesssim S_{\min\{L,M\}},
\]
by the same tail estimate when $M<L$. Therefore \eqref{eq:upper} on $\widetilde{\vec f}$ and \eqref{eq:maxprod} imply the upper bound in \eqref{eq:latbound}.

\emph{Convergence for general functions.} Suppose $S_\infty<\infty$. For every $x$ and $R>0$, H\"older's inequality in each ball of radius $2^{j+1}R$ gives
\[
 \int_{|\vec y|>R}|K_\Omega(\vec y)|\prod_{i=1}^m |f_i(x-y_i)|\dd\vec y
 \lesssim \norm{\Omega}_\infty\prod_{i=1}^m\norm{f_i}_{p_i}
              \sum_{j\ge0}(2^jR)^{-d/p}.
\]
The series tends to zero as $R\to\infty$. For the inner radius it suffices to prove
\[
 D(\vec f)(x)\coloneqq\lim_{\delta\downarrow0}\sup_{0<a<b<\delta}
 |T_{\Omega,a,b}(\vec f)(x)|=0\quad\text{almost everywhere}.
\]
Fix a ball $E$. On $E$ every truncation with $b<1$ is unchanged if we restrict all factors to the concentric ball of radius one larger. Denote these restrictions again by $f_i$. Set $f_{i,N}\coloneqq f_i\one_{\{|f_i|\le N\}}$ for finite $p_i$ and $f_{i,N}\coloneqq f_i$ otherwise. Telescoping the products and using \eqref{eq:up-endpoint} yields
\[
 \left\|\sup_{0<a<b<1}
 |T_{\Omega,a,b}(\vec f)-T_{\Omega,a,b}(\vec f_N)|\right\|_{p,\infty}
 \lesssim B\sum_{i:\,p_i<\infty}\norm{f_i-f_{i,N}}_{p_i}
                 \prod_{\substack{1\le l\le m\\ l\ne i}}\norm{f_l}_{p_l}\longrightarrow0 .
\]
For fixed $N$ the factors are bounded and compactly supported. Mollification by a nonnegative smooth approximate identity gives $L^{4m}$ convergence and preserves the supremum bounds. In each telescoping term \eqref{eq:up-bounded} uses $L^{4m}$ only in the varying position. Thus the maximal error tends to zero in $L^{4m}$. For smooth factors, subtracting their product at $x$ by \eqref{eq:zero} leaves an integrable singularity of order $|\vec y|^{1-md}$. Thus $D=0$ for the smooth tuples. The inequality
\[
 D(\vec u)\le D(\vec v)+\sup_{0<a<b<1}|T_{\Omega,a,b}(\vec u)-T_{\Omega,a,b}(\vec v)|
\]
and convergence of the error in measure give $D(\vec f_N)=0$ and then $D(\vec f)=0$ almost everywhere. Exhaustion by balls and the tail bound now give the joint limit \eqref{eq:joint}.
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proofs of Lemma~\ref*{lem:interior} and Lemma~\ref*{lem:up-bounded}]{\texorpdfstring{Proofs of \Lemref{lem:interior} and \Lemref{lem:up-bounded}}{Proofs of Lemma~\ref*{lem:interior} and Lemma~\ref*{lem:up-bounded}}}
We first estimate the principal value in $L^2$. A comparison on cubes then gives the maximal bound with only one finite exponent.

\begin{proof}[Proof of \Lemref{lem:interior}]
We estimate the two highest frequencies by square functions. The remaining factors will be controlled by maximal functions.

Let $P_j$ have multiplier $\varphi(2^{-j}\xi)$, where $\varphi$ is real, even, smooth, one on the unit ball and zero outside the ball of radius two. For $\Delta_j\coloneqq P_j-P_{j-1}$ we use
\begin{equation}\label{eq:lp-dini}
 \left\|\left(\sum_{j\in\Z}|\Delta_j f|^2\right)^{1/2}\right\|_r
 \lesssim_{m,d}\norm f_r\qquad(r=2,2m).
\end{equation}
Indeed, for a finite $J\subseteq\Z$ and signs $\varepsilon_j$, the multiplier of $S\coloneqq\sum_{j\in J}\varepsilon_j\Delta_j$ is uniformly bounded by finite overlap. Its kernel $L$ satisfies
\[
 |\nabla L(x)|\lesssim\sum_{j\in\Z}2^{j(d+1)}(1+2^j|x|)^{-d-2}
 \lesssim |x|^{-d-1}\qquad(x\ne0).
\]
On maximal dyadic cubes $Q$ with $\av_Q|f(x)|\dd x>\lambda$, replacing $f$ by its average gives $f=g+\sum_Q b_Q$, where $b_Q=(f-f_Q)\one_Q$. With $Q^*\coloneqq4\sqrt d\,Q$ and $c_Q$ the center of $Q$,
\begin{align*}
 \norm g_2^2&\le2^d\lambda\norm f_1,\qquad
 \sum_Q\big(\lambda|Q^*|+\norm{b_Q}_1\big)\lesssim\norm f_1,\\
 \int_{\R^d\setminus Q^*}|Sb_Q(x)|\dd x
 &\le \int_Q|b_Q(y)|\int_{\R^d\setminus Q^*}|L(x-y)-L(x-c_Q)|\dd x\dd y
 \lesssim\norm{b_Q}_1 .
\end{align*}
Plancherel's theorem for $Sg$ and summation over $Q$ yield weak type $(1,1)$. For $1<r<2$, weak type on $f\one_{\{|f|>\lambda\}}$ and the $L^2$ estimate on its complement give
\[
 \norm{Sf}_r^r\lesssim_r\int_{\R^d}\left(
 |f(x)|\int_0^{|f(x)|}\lambda^{r-2}\dd\lambda+
 |f(x)|^2\int_{|f(x)|}^\infty\lambda^{r-3}\dd\lambda\right)\dd x
 \lesssim_r\norm f_r^r .
\]
Duality gives the uniform bound at $2m$. For independent uniform signs, $\sum_{j\in J}|\Delta_j f|^2=\mathbb E|Sf|^2$. Jensen's inequality and increasing finite sets $J$ give \eqref{eq:lp-dini}.

\emph{Decomposition into annuli.} Let $\sum_{l\in\Z}\psi(2^{-l}\vec y)=1$ away from zero, with $\psi$ smooth, radial and supported where $1/2\le|\vec y|\le2$. By \eqref{eq:zero},
\[
 K_l(\vec y)\coloneqq\psi(2^{-l}\vec y)K_\Omega(\vec y),\qquad
 \int_{\R^{md}} K_l(\vec y)\dd\vec y=0 .
\]
We pair a finite sum of the corresponding operators with a Schwartz function $u_0$, using the bilinear pairing. Initially we replace each of the $m+1$ functions by $\sum_{j=-N}^N\Delta_j u_i$ and order the frequency indices decreasingly, breaking ties by position. In each nonzero term the two largest indices $j$ and $j-c$ satisfy
\[
 2^{j-1}\le m2^{j-c+1},\qquad 0\le c\le 2+\log_2 m ,
\]
since the frequencies sum to zero. For fixed leading positions and $c$, every remaining sum telescopes to $(P_{j-c}-P_{-N-1})u_i$ or $(P_{j-c-1}-P_{-N-1})u_i$.

At least one leading factor occurs among $u_1,\ldots,u_m$. In these $m$ variables we insert smooth frequency cutoffs at scale $2^j$ equal to one on the corresponding supports, with an annular cutoff for a leading factor. Their product replaces $K_l$ by $K_l*\Phi_j$, where $\Phi_j(\vec y)\coloneqq2^{jmd}\Phi(2^j\vec y)$ for one of finitely many Schwartz functions $\Phi$ of integral zero. For $n\coloneqq l+j$, $r\coloneqq\max\{2^l,2^{-j}\}$, and $w_r(y)\coloneqq r^{-d}(1+|y|/r)^{-d-1}$ we claim
\begin{equation}\label{eq:dini-shell}
 |K_l*\Phi_j(\vec y)|\lesssim b_n\prod_{i=1}^m w_r(y_i),\qquad
 b_n\coloneqq\begin{cases}
  2^n\norm\Omega_\infty,&n<0,\\
  \eta(2^{-n})+2^{-n}\norm\Omega_\infty,&n\ge0 .
 \end{cases}
\end{equation}
If $n<0$, cancellation of $K_l$ and $|\vec z|\le2^{l+1}\le r$ on its support give
\begin{align*}
 |K_l*\Phi_j(\vec y)|
 &\lesssim r^{-md-1}(1+|\vec y|/r)^{-m(d+1)}
 \int_{\R^{md}}|\vec z|\,|K_l(\vec z)|\dd\vec z\\
 &\lesssim 2^n\norm\Omega_\infty\prod_{i=1}^m w_r(y_i).
\end{align*}
If $n\ge0$, dilation reduces the claim to $l=0$ and $j=n$. For $|\vec z|\le1/8$, whenever either kernel value is nonzero both arguments have lengths between $3/8$ and $17/8$. The shorter spherical arc between their directions splits into at most $C(1+2^n|\vec z|)$ pieces of chordal length at most $2^{-n}$. Hence
\begin{align*}
 |K_0(\vec y-\vec z)-K_0(\vec y)|
 &\lesssim(1+2^n|\vec z|)\eta(2^{-n})+|\vec z|\norm\Omega_\infty,\\
 \int_{\R^{md}}|\vec z|\,|\Phi_n(\vec z)|\dd\vec z
 &\lesssim2^{-n}.
\end{align*}
Cancellation of $\Phi_n$ now gives $|K_0*\Phi_n|\lesssim b_n$, since its tail on $|\vec z|>1/8$ has mass $O(2^{-n})$. For $|\vec y|>4$ only $|\vec z|\ge|\vec y|/2$ contributes, giving an additional factor $|\vec y|^{-m(d+1)}$ by rapid decay. This proves \eqref{eq:dini-shell}.

\emph{Summation over the frequency scales.} For fixed $n$ let $r_j\coloneqq2^{-j}\max\{2^n,1\}$. Each low projection is bounded by $C\cM u_i$ in absolute value, and the convolution against $w_{r_j}$ in \eqref{eq:dini-shell} costs at most $C\cM(\cM u_i)$. For $v_j=\Delta_{j-c'}u_i$, $1\le i\le m$, $c'\in\{0,c\}$, and $h\ge0$ with $\norm h_{m/(m-1)}=1$,
\begin{align*}
 \int_{\R^d}\sum_{j\in\Z}(w_{r_j}*|v_j|)^2 h\dd x
 &\lesssim\sum_{j\in\Z}\int_{\R^d}|v_j|^2(w_{r_j}*h)\dd x\\
 &\lesssim\left\|\sum_{j\in\Z}|v_j|^2\right\|_m\norm{\cM h}_{m/(m-1)}
 \lesssim \norm{u_i}_{2m}^2
\end{align*}
by Cauchy's inequality, the maximal theorem and \eqref{eq:lp-dini}. The test factor $u_0$ requires only $\cM u_0$ or its square function in $L^2$. Duality in $h$, Cauchy's inequality in $j$ for the two leading factors, and H\"older's inequality in $x$ with exponents $2,2m,\ldots,2m$ bound the absolute sum of the grouped terms by
\[
 C\sum_{n\in\Z} b_n\norm{u_0}_2\prod_{i=1}^m\norm{u_i}_{2m}
 \lesssim B\norm{u_0}_2\prod_{i=1}^m\norm{u_i}_{2m}.
\]
For finitely many shells, $N\to\infty$ is justified by convergence of $P_N-P_{-N-1}$ to the identity in the indicated finite Lebesgue norms and $\norm{K_l}_1<\infty$. Duality in $u_0$ gives a uniform $L^2$ estimate. The sums over $|l|\le H$ converge pointwise to the principal value as $H\to\infty$ by cancellation near zero and compact support of the functions at infinity. Fatou's lemma proves \eqref{eq:up-interior}.
\end{proof}

\Needspace{6\baselineskip}
\begin{proof}[Proof of \Lemref{lem:up-bounded}]
For $u_i\in C_c^\infty(\R^d)$ with $\norm{u_i}_\infty\le1$ for $i>1$, write $F\coloneqq T_\Omega(\vec u)$ and $H\coloneqq\cM_{2m}u_1$. Then $F\in L^2$ by \Lemref{lem:interior}. Also $F\in L^\infty$ by cancellation on $|\vec y|<1$ and the bound $\norm\Omega_\infty\prod_{i=1}^m\norm{u_i}_1$ for the absolute tail on $|\vec y|\ge1$.

Fix a cube $Q$ of side $r$ and $x\in Q$. With $c\coloneqq20\sqrt{md}$, choose a smooth cutoff $0\le\chi\le1$ equal to one on $cQ$ and supported in $2cQ$. By \eqref{eq:up-interior},
\[
 \av_Q |T_\Omega(\chi u_1,\ldots,\chi u_m)(y)|\dd y
 \lesssim |Q|^{-1/2}B\prod_{i=1}^m\norm{\chi u_i}_{2m}
 \lesssim B H(x).
\]
For $V\coloneqq F-T_\Omega(\chi u_1,\ldots,\chi u_m)$ the integrand in the source variables $z_i$ contains $1-\prod_{i=1}^m\chi(z_i)$. On its support $X\coloneqq(x-z_1,\ldots,x-z_m)$ has $|X|\ge4\sqrt{md}\,r$. For $y\in Q$, $Y\coloneqq(y-z_1,\ldots,y-z_m)$ satisfies $|X-Y|\le\sqrt{md}\,r$. Thus both integrals in $V(y)-V(x)$ converge absolutely. With $R_j\coloneqq 2^j4\sqrt{md}\,r$,
\begin{align*}
 |K_\Omega(Y)-K_\Omega(X)|
 &\lesssim R_j^{-md}\big(\eta(2^{-j})+2^{-j}\norm\Omega_\infty\big)
 \qquad(R_j\le|X|<2R_j),\\
 |V(y)-V(x)|&\lesssim H(x)\sum_{j\ge0}\big(\eta(2^{-j})+2^{-j}\norm\Omega_\infty\big)
 \lesssim BH(x).
\end{align*}
Here we integrated over $|x-z_i|\le2R_j$ in each variable. The integrands of $V(x)$ and $T_{\Omega,r}(\vec u)(x)$ differ only on $r\le|X|\le Cr$, where the absolute error integrates to at most $C\norm\Omega_\infty H(x)$. Together with the local estimate this gives
\begin{equation}\label{eq:up-comparison}
 \av_Q |F(y)-T_{\Omega,r}(\vec u)(x)|\dd y
 \lesssim BH(x)\qquad(x\in Q).
\end{equation}

For the principal value, \eqref{eq:up-comparison} implies $\av_Q|F(y)-F_Q|\dd y\lesssim B\inf_Q H$. Let $U$ be the dyadic maximal function of $F$ and $A\coloneqq2^{d+1}$. On each maximal dyadic cube $Q$ with $\av_Q|F(y)|\dd y>\lambda$ we have $|F_Q|\le2^d\lambda$. The points of $Q$ where $U>A\lambda$ are detected by subcubes of $Q$. If $\inf_Q BH\le\gamma\lambda$, weak type $(1,1)$ gives the first inequality below on $Q$. Summing over these cubes and including the remaining cubes in $\{BH>\gamma\lambda\}$ gives the second.
\begin{align*}
 |\{U>A\lambda\}\cap Q|
 &\le|\{\cM((F-F_Q)\one_Q)>2^d\lambda\}|
 \lesssim\gamma|Q|,\\
 |\{U>A\lambda\}|
 &\le|\{BH>\gamma\lambda\}|+C\gamma|\{U>\lambda\}|.
\end{align*}
Since $F\in L^2\cap L^\infty$, $U\in L^{4m}$. Integration against $4m\lambda^{4m-1}\dd\lambda$ over $(0,\infty)$ gives
\[
 (A^{-4m}-C\gamma)\norm U_{4m}^{4m}\le\gamma^{-4m}B^{4m}\norm H_{4m}^{4m}.
\]
For sufficiently small fixed $\gamma>0$, $\norm F_{4m}\le\norm U_{4m}\lesssim B\norm H_{4m}$.

Next, taking $Q$ centered at $x$ in \eqref{eq:up-comparison} and varying $r$ gives
\[
 T_\Omega^{**}(\vec u)\le 2T_\Omega^*(\vec u)\lesssim \cM F+BH,
 \qquad
 \norm{T_\Omega^{**}(\vec u)}_{4m}\lesssim B\norm{u_1}_{4m}.
\]
\par\Needspace{8\baselineskip}
For general $\vec u$, restriction to increasing balls and mollification give smooth compactly supported $\vec u_n\to\vec u$ in $L^1_{\rm loc}$ without increasing any of the indicated norms.
For fixed $x$ and $0<a<b<\infty$ the kernel on the annulus is bounded by $a^{-md}\norm\Omega_\infty$. Each term in the telescoping difference has one factor tending to zero in $L^1(B(x,b))$ and all other factors bounded there in $L^1$. Integration in separate variables gives
\[
 |T_{\Omega,a,b}(\vec u)(x)|
 =\lim_{n\to\infty}|T_{\Omega,a,b}(\vec u_n)(x)|
 \le\liminf_{n\to\infty}T_\Omega^{**}(\vec u_n)(x)
 \qquad(0<a<b<\infty).
\]
The right side is independent of $a,b$. Taking the supremum on the left and applying Fatou's lemma gives \eqref{eq:up-bounded}. Block permutations preserve $B$.
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proofs of Lemma~\ref*{lem:up-endpoint} and Lemma~\ref*{lem:cells}]{\texorpdfstring{Proofs of \Lemref{lem:up-endpoint} and \Lemref{lem:cells}}{Proofs of Lemma~\ref*{lem:up-endpoint} and Lemma~\ref*{lem:cells}}}
Both proofs require control at the two boundary spheres. We separate the contribution of each boundary before taking the supremum over the radii.

\begin{proof}[Proof of \Lemref{lem:up-endpoint}]
By homogeneity we may assume $B>0$ and $\norm{f_i}_{p_i}=1$. For each finite $p_i$ let $\mathcal Q_i$ consist of the maximal dyadic cubes $Q$ with $\av_Q |f_i(x)|\dd x>1$. Write
\[
 b_{i,Q}\coloneqq(f_i-(f_i)_Q)\one_Q,\qquad
 b_i\coloneqq\sum_{Q\in\mathcal Q_i}b_{i,Q},\qquad
 h_i\coloneqq f_i-b_i .
\]
The parent averages, differentiation and Jensen's inequality give
\begin{align*}
 \sum_{Q\in\mathcal Q_i}|Q|
 &\le\sum_{Q\in\mathcal Q_i}\int_Q |f_i(x)|^{p_i}\dd x\le1,\qquad
 \norm{b_{i,Q}}_1\le2^{d+1}|Q|,\\
 \norm{h_i}_\infty&\le2^d,\qquad \norm{h_i}_{p_i}\le1.
\end{align*}
For $p_i=\infty$ let $h_i\coloneqq f_i$ and $b_i\coloneqq0$. Since $\norm{h_1}_{4m}^{4m}\le\norm{h_1}_\infty^{4m-1}\norm{h_1}_1$, \eqref{eq:up-bounded} gives $\norm{T_\Omega^{**}(\vec h)}_{4m}\lesssim B$.

Let $G$ be the complement of
\[
 \bigcup_{i:\,p_i<\infty}\left(\{\cM(|f_i|^{p_i})>1\}
       \cup\bigcup_{Q\in\mathcal Q_i}100\sqrt d\,Q\right).
\]
Then $|G^c|\lesssim1$ and $\cM f_i\le1$ on $G$. For fixed radii, replacing $f_i$ successively by $h_i$ yields differences with one factor $b_i$, which we place first, and remaining factors $g_l$ satisfying $\cM g_l\lesssim1$ on $G$.

Fix $x\in G$, $Q\in\mathcal Q_i$, $s\in Q$, and set $\vec y_s\coloneqq(x-s,y_2,\ldots,y_m)$, $\vec y_Q\coloneqq\vec y_{c_Q}$, where $c_Q$ is the center of $Q$. Let $K\coloneqq K_\Omega$ and $\chi(\vec y)\coloneqq\one_{\{a<|\vec y|<b\}}$. Since $\int_Q b_{i,Q}(s)\dd s=0$, the truncated kernel can be replaced by
\[
 [K(\vec y_s)-K(\vec y_Q)]\chi(\vec y_s)
          +K(\vec y_Q)[\chi(\vec y_s)-\chi(\vec y_Q)].
\]
We have $|\vec y_s-\vec y_Q|\le\sqrt d\,\ell(Q)/2$ and $|\vec y_Q|\ge50\sqrt d\,\ell(Q)$. For $R_j\coloneqq 2^j4\sqrt d\,\ell(Q)$, $j\ge0$, on $R_j\le|\vec y_Q|<2R_j$,
\begin{align*}
 |K(\vec y_s)-K(\vec y_Q)|&\lesssim R_j^{-md}\big(\eta(2^{-j})+2^{-j}\norm\Omega_\infty\big),\\
 \int_{|y_l|\le 2R_j}|g_l(x-y_l)|\dd y_l&\lesssim R_j^d\cM g_l(x)\lesssim R_j^d\qquad(2\le l\le m).
\end{align*}
Consequently the first term, summed over $Q$, contributes at most $CE_i(x)$ uniformly in $a,b$, where
\begin{align*}
 E_i(x)&\coloneqq\sum_{Q\in\mathcal Q_i}\norm{b_{i,Q}}_1
 \sum_{j\ge0}\big(\eta(2^{-j})+2^{-j}\norm{\Omega}_\infty\big)
       R_j^{-d}\one_{\{|x-c_Q|\le 2R_j\}},\\
 \int_G E_i(x)\dd x&\lesssim B\sum_{Q\in\mathcal Q_i}\norm{b_{i,Q}}_1\lesssim B .
\end{align*}

\emph{The two boundary terms.} If the indicators differ, some $r\in\{a,b\}$ lies between the two lengths. Since $|\vec y_s-\vec y_Q|\le|\vec y_Q|/100$, both lengths belong to $[r/2,2r]$. For each such $r$ we sum over $Q$ before taking the supremum in the radii. Disjointness bounds the absolute boundary contribution by
\begin{align*}
 &C\norm{\Omega}_\infty r^{-md}
 \int_{|x-s|\le 2r}|b_i(s)|\dd s
 \prod_{l=2}^m\int_{|y|\le2r}|g_l(x-y)|\dd y\\
 &\qquad\lesssim \norm{\Omega}_\infty\cM b_i(x)\prod_{l=2}^m\cM g_l(x)
 \lesssim \norm{\Omega}_\infty ,
\end{align*}
because $\cM b_i\le\cM f_i+\cM h_i$. These absolute bounds justify summation for almost every $x\in G$ even when $a,b$ are arbitrarily close. Hence
\[
 T_\Omega^{**}(\vec f)(x)\le T_\Omega^{**}(\vec h)(x)+C\left(B+\sum_{i:\,p_i<\infty}E_i(x)\right)
 \qquad\text{a.e.\ on }G.
\]
\emph{Arbitrary heights.} Chebyshev's inequality and $|G^c|\lesssim1$ yield $|\{T_\Omega^{**}(\vec f)>C_0 B\}|\le C_1$. For $\lambda>0$ let $u\coloneqq(C_0B/\lambda)^{p/d}$ and $f_{i,u}(x)\coloneqq u^{d/p_i}f_i(ux)$. Then $\norm{f_{i,u}}_{p_i}=1$, and dilation of both radii gives
\begin{align*}
 T_\Omega^{**}(\vec f_u)(x)&=u^{d/p}T_\Omega^{**}(\vec f)(ux),\\
 |\{T_\Omega^{**}(\vec f)>\lambda\}|&=u^d|\{T_\Omega^{**}(\vec f_u)>C_0B\}|
 \le C_1(C_0B/\lambda)^p.
\end{align*}
Since $1/p\le m$, this proves \eqref{eq:up-endpoint} uniformly in $\vec p$.
\end{proof}

\Needspace{7\baselineskip}
\begin{proof}[Proof of \Lemref{lem:cells}]
For $x\in Q_z$, $u_i\in\Z^d$, and $w_i\in Q_{u_i}$, the two kernel arguments satisfy
\[
 \vec y\coloneqq(z-u_1,\ldots,z-u_m),\qquad
 \vec v\coloneqq(x-w_1,\ldots,x-w_m),\qquad
 |\vec v-\vec y|\le\sqrt{md}.
\]
Each product cell has volume one. For $r\ge1$ and fixed $c\ge1$ we have
\begin{align*}
 \sum_{\substack{\vec u\in\Z^{md}\\|\vec y|\le cr}}\prod_{i=1}^m|f_i(u_i)|
 &\le\prod_{i=1}^m\sum_{|z-u_i|\le cr}|f_i(u_i)|
 \le \prod_{i=1}^m\int_{B(x,(c+2\sqrt d)r)}|\widetilde f_i(w)|\dd w\\
 &\lesssim_{c,m,d}r^{md}\prod_{i=1}^m\cM(\widetilde f_i)(x).
\end{align*}
If the annular indicators differ, both lengths are within $\sqrt{md}$ of an endpoint $r\in\{a,b\}$. The contributing length exceeds $a\ge1$ and is therefore comparable to $r$, even if $r\le2\sqrt{md}$. Thus the two boundary contributions together are bounded by $C\norm\Omega_\infty\prod_{i=1}^m\cM(\widetilde f_i)(x)$. The same reasoning with $r=1$ handles $|\vec y|\le4\sqrt{md}$ when both indicators equal one.

On the remaining common support let $r\coloneqq2^ja$ with $r\le|\vec y|<2r$. Then $0\le j<L$ and
\begin{align*}
 \left|\frac{\vec y}{|\vec y|}-\frac{\vec v}{|\vec v|}\right|
 &\lesssim r^{-1}\le2^{-j}/R,\\
 |K_\Omega(\vec y)-K_\Omega(\vec v)|
 &\lesssim r^{-md}\big(\eta(2^{-j}/R)+r^{-1}\norm\Omega_\infty\big).
\end{align*}
Indeed the shorter spherical arc splits into a bounded number of pieces of chordal length at most $2^{-j}/R$.
Summing over the shells gives \eqref{eq:cells}, since $\sum_{j\ge0}(2^ja)^{-1}\le2$. For Lipschitz $\Omega$,
\[
 \sum_{j=0}^L\eta(2^{-j}/R)\le R^{-1}\Lip(\Omega)\sum_{j\ge0}2^{-j}=2R^{-1}\Lip(\Omega).\qedhere
\]
\end{proof}

\Needspace{10\baselineskip}

\section[Proof of Proposition~\ref*{prop:grid}]{\texorpdfstring{Proof of \Propref{prop:grid}}{Proof of Proposition~\ref*{prop:grid}}}\label{sec:grid}
For each $M$, we prove \Propref{prop:grid} with one even kernel independent of the width $L$ and the exponents.
\Lemref{lem:grid-kernel} controls its modulus and mean, and \Lemref{lem:grid} gives the continuous lower bound, including the uniform estimate on partial annuli needed in \Secref{sec:div}.
\Lemref{lem:sample} concerns only the discrete lower bound.

We normalize $\omega(1)=1$ and recall that $h=2$ for $d\ge2$ and $h=3$ for $d=1$.
For integers $j\ge0$, let $E_j$ consist of the directions
\[
 v/|v|,\qquad v\in\Z^{md},\quad 0<|v|\le 8m\,2^j,
\]
together, when $m\ge h$, with the sets
\[
 \{\theta\in\Sph^{md-1}:\Pi(\sigma\theta)\in\R v\},
 \qquad v\in\Z^{d(h-1)},\quad 0<|v|\le8m\,2^j,
\]
where $\Pi\vec y\coloneqq(y_1-y_2,\ldots,y_1-y_h)$ and $\sigma$ runs over all permutations of the $m$ blocks.
The differences in $\Pi$ eliminate the common translation in the continuous problem. The first family records the discrete samples.

Let $A\coloneqq2md+4$ and $\delta\coloneqq2^{-a}$ for a positive integer $a$ to be fixed below. For nonnegative integers $l$ and for $l=\infty$, define
\begin{equation}\label{eq:grid-layers}
 \delta_j\coloneqq\delta 2^{-Aj},\qquad b_j\coloneqq\omega(\delta_j),\qquad
 H_l(\theta)\coloneqq\sup_{0\le j\le l}
     b_j\big(1-\delta_j^{-1}\dist(\theta,E_j)\big)_+ .
\end{equation}
The supremum preserves a common modulus even when $\sum_{j\ge0} b_j$ diverges.
Integration over successive annuli will recover the sum.
Writing $\overline F\coloneqq\int_{\Sph^{md-1}}F\dd\nu$, we set
\begin{equation}\label{eq:grid-kernel}
 \Omega_M\coloneqq\delta(H_n-\overline H_n),\qquad
 n\coloneqq\lfloor M/A\rfloor\quad(n=\infty\text{ if }M=\infty).
\end{equation}
For finite $l\ge0$ we also define
\[
 Q_l(\theta)\coloneqq\min\!\left\{1,\max_{0\le i\le l}
       \big(2-\delta_i^{-1}\dist(\theta,E_i)\big)_+\right\}.
\]

\begin{lemma}\label{lem:grid-kernel}
For a choice of $\delta$ depending only on $m,d$, each $\Omega_M$
belongs to $\cC_{\omega,M}$, is even and is invariant under permutations
of the coordinate blocks. All these kernels are bounded below by a
positive constant on a common neighborhood of
$\theta^0=(e_1,\ldots,e_1)/\sqrt m$. Moreover, for finite $0\le l\le n$,
\begin{equation}\label{eq:grid-means}
 \overline Q_l\le\tfrac14,\qquad
 0\le\overline H_n-\overline H_l\lesssim 2^{-(A-md)l},\qquad
 \Lip(H_l)+\Lip(Q_l)\le 2\delta_l^{-1}.
\end{equation}
\end{lemma}

Fix a nonnegative $\varphi\in C_c^\infty(B(0,1))$ of integral one.
For $t>0$ and an integer $J\ge1$ define
\begin{equation}\label{eq:grid-period}
 G_{t,J}(z)\coloneqq\sum_{v\in\Z^d}\rho^{-d}
      \varphi\!\left(\frac{z-tv}{t\rho}\right),\qquad
 \rho\coloneqq c_3 2^{-AJ},\qquad 0<c_3\le\frac{\delta}{8\sqrt m}.
\end{equation}
Each axis-parallel period cube has mass $t^d$. For $P\subseteq\{1,\ldots,m\}$,
let $g_i=G_{t,J}$ if $i\in P$ and $g_i=1$ otherwise. Only finite annuli occur with these periodic functions.

\begin{lemma}\label{lem:grid}
Let $AJ\le M$. For every $x\in\R^d$, every $P$, and every $t\le u\le2^{J+1}t$,
\begin{equation}\label{eq:grid-tail}
 T_{\Omega_M,u,2^{J+1}t}(\vec g)(x)
    \ge c\,\one_{\{u=t,\ |P|\ge h\}} S_J-C .
\end{equation}
The integral vanishes when $P$ is empty.
\end{lemma}

\begin{lemma}\label{lem:sample}
Let $\Lambda=\Z^{md}$. For $m=2$ and $d=1$, we may also take $\Lambda=(2\Z)\times(2\Z+1)$ or $\Lambda=(2\Z+1)\times(2\Z)$.
For every integer $L\ge1$,
\begin{equation}\label{eq:sample}
 \sum_{\substack{\vec y\in\Lambda\\1<|\vec y|<2^L}}K_{\Omega_M}(\vec y)
 \ge cS_{\min(L,M)}-C .
\end{equation}
\end{lemma}

\Needspace{6\baselineskip}
\begin{proof}[Proof of \Propref{prop:grid}]
We first prove \eqref{eq:lower} and \eqref{eq:lower-pv} for $k\ge h$, then \eqref{eq:latlower} for all $k\ge2$.

\emph{Lebesgue measure.} By permutation invariance we may take $p_1=\cdots=p_h=1$.
The same smooth nonnegative function of mass one in all positions gives a constant lower bound, even for $M=0$.
Indeed, if its support lies in a sufficiently small ball about $-3e_1/(2\sqrt m)$, then for $x$ close to zero the integrand is supported in $1<|\vec y|<2$ with directions in the neighborhood of $\theta^0$ in \Lemref{lem:grid-kernel}.
Both the principal value and the annular integral exceed a positive constant there, and the function norms are bounded uniformly for $1\le p_i\le\infty$.

For $L\ge1$ let $J\coloneqq\lfloor\min(L,M)/A\rfloor$. Monotonicity of $\omega$ gives $S_{\min(L,M)}\le A S_J$ by grouping indices in blocks of length $A$.
The preceding test covers $J=0$. For $J\ge1$ let $N\coloneqq 2^{J+1}\le2^L$.
Choose $0\le\chi\le1$ smooth, equal to one on $[-2,2]^d$ and supported in $(-3,3)^d$. Define
\[
 f_i(z)\coloneqq
 \begin{cases}
   \chi(z/N) G_{1,J}(z), & i\le h,\\
   \chi(z/N), & i>h .
 \end{cases}
\]
The period mass and the bound on $\chi$ give
\[
 \norm{f_i}_1\lesssim N^d\quad(1\le i\le m),\qquad
 \norm{f_i}_{p_i}\lesssim N^{d/p_i}\quad(i>h),\qquad
 \prod_{i=1}^m\norm{f_i}_{p_i}\lesssim N^{d/p}.
\]
For $x\in[-N,N]^d$ all cutoff factors equal one on $|\vec y|<N$. Thus \eqref{eq:grid-tail} with $u=t=1$ and the absolute tail bound give
\begin{align*}
 T_{\Omega_M,1,N}(\vec f)(x)&\ge cS_J-C,\\
 \int_{|\vec y|\ge N}|K_{\Omega_M}(\vec y)|
           \prod_{i=1}^m f_i(x-y_i)\dd\vec y
 &\lesssim N^{-md}\prod_{i=1}^m\norm{f_i}_1\lesssim 1 .
\end{align*}
Consequently $T_{\Omega_M,1,2^L}(\vec f)(x)\ge c S_J-C'$.

For the principal value we restrict to $\dist(x_1,\Z)\ge1/4$, where $x_1$ is the first coordinate of $x$.
This leaves half of the cube. Since $\rho\le1/8$, a grid factor vanishes for $|\vec y|<1/8$. The unit period mass gives
\[
 \int_{1/8\le|\vec y|\le1}|K_{\Omega_M}(\vec y)|
      \prod_{i=1}^m f_i(x-y_i)\dd\vec y
 \lesssim\prod_{i=1}^m\int_{B(x,1)}f_i(z)\dd z\lesssim1 .
\]
Thus $T_{\Omega_M}(\vec f)(x)\ge c S_J-C''$ there.
In both tests the measure to the power $1/p$ is comparable to $N^{d/p}$ uniformly since $1/p\le m$.
After division by the product of norms the better of the two choices of functions gives
\[
 \max\{c_0,c_1 S_J-C_1\}\gtrsim S_J\gtrsim S_{\min(L,M)} .
\]
This proves \eqref{eq:lower}. Given $0<A_0\le S_M$ finite, we may choose $L$ with $S_{\min(L,M)}\ge A_0/2$, since these sums increase to $S_M$. The kernel is unchanged, which gives \eqref{eq:lower-pv}.

\emph{Counting measure.}
Let $R=2^L$ and $F_i=[-2R,2R)^d\cap\Z^d$. For $d=1$, $m=2$ we take instead the even and odd points of this interval, respectively, with $2R$ points in each set.
If $z\in[-R,R)^d\cap\Z^d$ and $|\vec y|<R$, then $z-y_i\in[-2R,2R)^d$ for every $i$. Thus \eqref{eq:sample}, with the parity class determined by $z$ when needed, gives
\[
 \|T^{\Z}_{\Omega_M,1,2^L}(\one_{F_1},\ldots,\one_{F_m})\|_{\ell^{p,\infty}}
 \gtrsim (cS_{\min(L,M)}-C)_+ R^{d/p},\qquad
 \prod_{i=1}^m(\#F_i)^{1/p_i}\lesssim R^{d/p}.
\]
For $L=1$ the strict annulus contains no point of either parity class. To cover all bounded $S_{\min(L,M)}$, take $F_1=\{-e_1\}$, $F_2=\{e_1\}$ and $F_i=\{0\}$ for $i>2$.
At $z=0$ the only contributing vector $(e_1,-e_1,0,\ldots,0)$ has length $\sqrt2$ and direction in $E_0$.
There $H_n\ge b_0$, $\overline H_n\le b_0/4$ and $b_0\ge\delta$. This proves \eqref{eq:latlower}.
Multiplying the normalized kernel by $\omega(1)$ restores the given modulus and all three lower bounds.
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proof of Lemma~\ref*{lem:grid-kernel}]{\texorpdfstring{Proof of \Lemref{lem:grid-kernel}}{Proof of Lemma~\ref*{lem:grid-kernel}}}
\begin{proof}
Each lattice direction belongs to a line of codimension $md-1\ge1$. When $m\ge h$, $\Pi$ is onto, and the inverse image of a line has codimension $d(h-1)-1\ge1$.
In both cases the intersection with the sphere lies in a great sphere.
A strip of width $r$ about the latter has normalized measure $O_{m,d}(r)$.
Counting the vectors and permutations gives
\[
 \nu\{\theta:\dist(\theta,E_j)<2\delta_j\}
 \lesssim 2^{mdj}\delta_j=\delta 2^{-(A-md)j}.
\]
Choose $\delta\le1/2$ such that the sum of these measures is at most
$1/4$. This proves the first bound in \eqref{eq:grid-means}. Summing
only over $j>l$ gives the second, since $0\le H_n\le b_0\le1$.
The last inequality follows from the Lipschitz bound for distance functions.

For $0<t<\delta_j$, subadditivity gives
$b_j\le\lceil\delta_j/t\rceil\omega(t)$. Hence, for $0<t\le2$,
\[
 b_j\min(1,t/\delta_j)\le2\omega(t).
\]
This bounds the increment of each term in \eqref{eq:grid-layers}
at distance $t$. The difference of two suprema is bounded in absolute
value by the supremum of the absolute differences. Hence the oscillation
of $H_n$ is at most $2\omega(t)$. Subtracting its average and multiplying
by $\delta\le1/2$ shows that
$\Omega_M$ has modulus at most $\omega$. For $M<\infty$,
$\Lip(\Omega_M)\le\delta/\delta_n=2^{An}\le2^M$.
The symmetries follow from those of $E_j$.
Finally, $\theta^0\in E_0$. Within distance $\delta/4$ of $\theta^0$
we have $H_n\ge3b_0/4$, whereas $\overline H_n\le b_0/4$.
Since $b_0=\omega(\delta)\ge\delta\omega(1)=\delta$, the lower
bound follows.
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proofs of Lemma~\ref*{lem:grid} and Lemma~\ref*{lem:sample}]{\texorpdfstring{Proofs of \Lemref{lem:grid} and \Lemref{lem:sample}}{Proofs of Lemma~\ref*{lem:grid} and Lemma~\ref*{lem:sample}}}
Both arguments compare a weighted integral on a dyadic annulus with its spherical average. Only the continuous estimate must also cover a partially truncated annulus.

\begin{proof}[Proof of \Lemref{lem:grid}]
We estimate each complete annulus first. Positivity of the weights will then control the one annulus cut by $u$. Finite annuli in \eqref{eq:ann} allow bounded $F$ of nonzero mean. Fix $x\in\R^d$ and write $I_j(F)\coloneqq T_{F,2^jt,2^{j+1}t}(\vec g)(x)$ for $0\le j\le J$. For Lipschitz $F$ on the sphere,
\begin{equation}\label{eq:grid-average}
 \big|I_j(F)-|\Sph^{md-1}|(\log 2)\overline F\big|
 \lesssim 2^{-j}\big(\norm{F}_\infty+\Lip(F)\big).
\end{equation}
Indeed, the change $\vec y=2^jt\vec z$ in all $m$ variables gives
\[
 I_j(F)=\int_{1<|\vec z|<2} K_F(\vec z)
                \prod_{i\in P}G_{t,J}(x-2^jt z_i)\dd\vec z.
\]
On every product cube $Q$ of side $2^{-j}$ in $\R^{md}$ with faces parallel to the coordinate axes, periodicity gives
\[
 \int_Q\prod_{i\in P}G_{t,J}(x-2^jt z_i)\dd\vec z
 =\big((2^jt)^{-d}t^d\big)^{|P|}\,2^{-jd(m-|P|)}=|Q|.
\]
In a tiling by these cubes, those meeting either boundary sphere have total volume $O_{m,d}(2^{-j})$. Their total contribution to the difference of the weighted and unweighted integrals is at most $C2^{-j}\norm F_\infty$, by positivity and the full cube masses.
On every interior cube the oscillation of $K_F$ is at most $C2^{-j}(\norm F_\infty+\Lip(F))$.
The unweighted integral equals $|\Sph^{md-1}|(\log2)\overline F$, proving \eqref{eq:grid-average}.
In particular, the absolute integral over any part of this annulus is bounded by $\norm{\Omega_M}_\infty I_j(1)\lesssim1$.

For $l=\lfloor j/(2A)\rfloor$ we have $l\le j\le J\le n$ and $2^{-j}\delta_l^{-1}\lesssim 2^{-j/2}$.
By \eqref{eq:grid-means} and \eqref{eq:grid-average},
\begin{align*}
 \delta^{-1} I_j(\Omega_M)
 &= I_j(H_n-H_l)+I_j(H_l-\overline H_l)
            -(\overline H_n-\overline H_l) I_j(1)\\
 &\ge I_j(H_n-H_l)-C\big(2^{-j/2}+2^{-(A-md)l}\big).
\end{align*}
The first term is nonnegative for every $P$ because $H_n\ge H_l$ and the weights are nonnegative.

Suppose $|P|\ge h$. Where the product is nonzero, choose $v_i\in\Z^d$ for $i\in P$ with $|y_i-(x-tv_i)|\le t\rho$, and let
\[
 W_i\coloneqq\begin{cases}
 x-tv_i,& i\in P,\\
 y_i,& i\notin P.
 \end{cases}
\]
Thus $|\vec y-W|\le\sqrt m\,t\rho$ and $W\ne0$ on $2^jt<|\vec y|<2^{j+1}t$.
For a permutation $\sigma$ placing $h$ members of $P$ first,
\[
 t^{-1}\Pi(\sigma W)\in\Z^{d(h-1)},\qquad
 t^{-1}|\Pi(\sigma W)|\le 2\sqrt{h-1}\,t^{-1}|W|\le8m\,2^j .
\]
Consequently $W/|W|\in E_j$ even when $\Pi(\sigma W)=0$, since every line contains zero. By \eqref{eq:grid-period},
\[
 \dist(\vec y/|\vec y|,E_j)
 \le 2|\vec y-W|/|\vec y|
 \le 2\sqrt m\,2^{-j}\rho\le\delta_j/4.
\]
On these directions $H_n\ge3b_j/4$. As $Q_l=1$ wherever $H_l>0$, we obtain
\begin{align*}
 H_n-H_l &\ge \tfrac34 b_j(1-Q_l),\\
 I_j(H_n-H_l)&\ge \tfrac34 b_j I_j(1-Q_l)\ge c b_j-C2^{-j/2},
\end{align*}
where the last inequality follows from \eqref{eq:grid-average} and $\overline Q_l\le1/4$.

For some $\gamma>0$ depending only on $m,d$ we have therefore proved
\[
 I_j(\Omega_M)\ge c\,\one_{\{|P|\ge h\}}b_j-C2^{-\gamma j}.
\]
For $u=t$, the disjoint annuli sum to the full range up to null boundaries. Grouping the indices of $S_J$ in blocks of length $A$ after the first $a$ gives
\[
 S_J\le a+A\sum_{j=0}^J b_j,\qquad
 T_{\Omega_M,t,2^{J+1}t}(\vec g)(x)=\sum_{j=0}^J I_j(\Omega_M)
 \ge c'\one_{\{|P|\ge h\}} S_J-C'.
\]
If $t<u<2^{J+1}t$, choose $q$ with $2^qt\le u<2^{q+1}t$. Splitting the joint annulus at the single radius $2^{q+1}t$ gives
\begin{align*}
 T_{\Omega_M,u,2^{J+1}t}(\vec g)(x)
 &= T_{\Omega_M,u,2^{q+1}t}(\vec g)(x)+\sum_{j=q+1}^J I_j(\Omega_M)\\
 &\ge -\norm{\Omega_M}_\infty I_q(1)-C\sum_{j=q+1}^J2^{-\gamma j}\ge -C' .
\end{align*}
The integral is zero at the upper endpoint and, by spherical cancellation, for $P=\varnothing$ throughout. This proves \eqref{eq:grid-tail}.
\end{proof}

\Needspace{6\baselineskip}
\begin{proof}[Proof of \Lemref{lem:sample}]
For $j\ge0$ let
\[
 I_j(G)\coloneqq
 \sum_{\substack{\vec y\in\Lambda\\2^j\le|\vec y|<2^{j+1}}}
 |\vec y|^{-md}G(\vec y/|\vec y|)
 =2^{-jmd}\sum_{\substack{\vec z\in2^{-j}\Lambda\\1\le|\vec z|<2}}K_G(\vec z).
\]
Let $\kappa=1$ for the full lattice and $\kappa=1/4$ for either parity class. For Lipschitz $G$,
\begin{equation}\label{eq:riemann}
 \left|I_j(G)-\kappa\,|\Sph^{md-1}|(\log 2)\overline G\right|
 \lesssim 2^{-j}\big(\norm G_\infty+\Lip(G)\big).
\end{equation}
Each cell $Q$ centered on $2^{-j}\Lambda$ has side $2^{-j}$ on the full lattice and $2^{1-j}$ in the parity cases. Thus $2^{-jmd}=\kappa|Q|$.
Let $B_j$ be the union of the closed cells meeting either boundary sphere. These cells lie within $O_{m,d}(2^{-j})$ of the spheres, hence $|B_j|\lesssim 2^{-j}$. Only centers in the half-open annulus contribute. Their total weight satisfies
\[
 2^{-jmd}\#\{\vec z\in 2^{-j}\Lambda\cap B_j:1\le|\vec z|<2\}
 \le \kappa |B_j|.
\]
The sum and the $\kappa$-weighted integral on the annular part of these cells together contribute at most $2\kappa|B_j|\norm G_\infty$ to the error. On each interior cell the oscillation of $K_G$ is at most $C2^{-j}(\norm G_\infty+\Lip(G))$. Summation gives \eqref{eq:riemann}.

For $n$ in \eqref{eq:grid-kernel} set $l=\min(n,\lfloor j/(2A)\rfloor)$.
By \eqref{eq:grid-means} and \eqref{eq:riemann},
\begin{align*}
 \delta^{-1} I_j(\Omega_M)
 &= I_j(H_n-H_l)+I_j(H_l-\overline H_l)
       -(\overline H_n-\overline H_l)I_j(1)\\
 &\ge I_j(H_n-H_l)-C2^{-\gamma j}
\end{align*}
for some $\gamma>0$. Indeed, $2^{-j}\delta_l^{-1}\lesssim2^{-j/2}$ and the mean difference vanishes if $l=n$.
For $j\le n$, every sampled direction belongs to $E_j$. On these directions $H_n\ge b_j$ and $H_n-H_l\ge b_j(1-Q_l)$. For $j>n$ we retain $H_n-H_l\ge0$.
Since $\kappa\ge1/4$ and $\overline Q_l\le1/4$, \eqref{eq:riemann} gives
\[
 I_j(1-Q_l)\ge c-C2^{-j/2},\qquad
 I_j(\Omega_M)\ge c'b_j\one_{\{j\le n\}}-C'2^{-\gamma' j}
\]
for some $\gamma'>0$. The half-open shells count each intermediate sphere once. The points of length one contribute $O_{m,d}(1)$ and must be removed.
For $q=\min(L-1,n)$, grouping the indices up to $\min(L,M)<a+A(q+1)$ gives
\begin{align*}
 S_{\min(L,M)}&\le a+A\sum_{j=0}^q b_j,\\
 \sum_{\substack{\vec y\in\Lambda\\1<|\vec y|<2^L}}K_{\Omega_M}(\vec y)
 &\ge \sum_{j=0}^{L-1} I_j(\Omega_M)-C
 \ge c''S_{\min(L,M)}-C'' .\qedhere
\end{align*}
\end{proof}

\Needspace{10\baselineskip}

\section[Proof of Proposition~\ref*{prop:odd}]{\texorpdfstring{Proof of \Propref{prop:odd}}{Proof of Proposition~\ref*{prop:odd}}}\label{sec:odd}
We prove \Propref{prop:odd} by translating the lattices in two coordinates to distinguish opposite directions.
\Lemref{lem:weights} distributes the prescribed modulus over scales.
\Lemref{lem:rays} controls the loss after a direction and its reflection can no longer be separated.
We divide $\omega$ by $\omega(1)$ and first treat $M=\infty$. Hence $\omega(1)=1$ until the final rescaling.
Let $\epsilon_j\coloneqq c_0 2^{-30j}$ for $j\ge1$, where $c_0\in(0,1)$ is a small dimensional constant to be fixed.

\begin{lemma}\label{lem:weights}
There are $c_j\ge0$ such that $\sum_{j\ge1}c_j\le2$ and
\begin{equation}\label{eq:weights}
 \sum_{j\ge1}c_j\min(1,t/\epsilon_j)\le2\omega(t)
 \quad(0\le t\le2),\qquad
 1+\sum_{j\ge1}c_j\min(j,L)\eqsim S_L\quad(L\ge1).
\end{equation}
\end{lemma}
Place the chosen $h$ positions first. For $d\ge2$ let $\pi {\vec y}$ consist of the first two coordinates of $y_1-y_2$. On the line let $\pi {\vec y}=(y_1-y_2,y_1-y_3)$.
In the variables $u_i=x-y_i$ take unit masses on $\Z^d$ in the first position.
For $d\ge2$ translate the lattice in the second position by $(\sqrt2,\sqrt3,0,\ldots,0)$.
For $d=1$ translate the second and third lattices by $\sqrt2$ and $\sqrt3$, respectively. In all remaining positions take Lebesgue measure.
Denote the resulting product measure in ${\vec y}$ by $\mu_x$. On its support,
\[
 w=\pi {\vec y}\in z+\Z^2,\qquad z=(\sqrt2,\sqrt3).
\]
Fix $C_0=3+\norm\pi$. For $j\ge1$ set
\begin{align*}
 \Gamma_j&\coloneqq \bigcup_{\substack{v\in z+\Z^2\\|v|\le C_0 2^j}}[0,\infty)v,\qquad
 \phi_j(\theta)\coloneqq\big(1-\epsilon_j^{-1}\dist(\pi\theta,\Gamma_j)\big)_+,\\
 \psi_j(\theta)&\coloneqq \phi_j(\theta)-\phi_j(-\theta),\qquad
 I_{jn}(x)\coloneqq\int_{2^{n-1}<|{\vec y}|\le2^n}|{\vec y}|^{-md}\psi_j({\vec y}/|{\vec y}|)\dd\mu_x({\vec y}).
\end{align*}

\begin{lemma}\label{lem:rays}
For $c_0$ sufficiently small, uniformly in $x$, $j$, and $L$,
\begin{equation}\label{eq:rays}
 \sum_{n=1}^{L}I_{jn}(x)\ge c\min(j,L)-C .
\end{equation}
\end{lemma}

\Needspace{5\baselineskip}
\begin{proof}[Proof of \Propref{prop:odd}]
Let $F(\theta)$ be the first coordinate of $\theta_1$ and define
\begin{equation}\label{eq:odd}
 \widetilde\Omega_\infty(\theta)\coloneqq c_*\left(F(\theta)+\tau\sum_{j\ge1}c_j\psi_j(\theta)\right).
\end{equation}
Since $|\psi_j|\le1$, \Lemref{lem:weights} gives uniform convergence.
For small $\tau>0$ the expression in parentheses is uniformly positive near $(e_1,\ldots,e_1)/\sqrt m$.

For $t=|\theta-\varphi|$ we have $|\psi_j(\theta)-\psi_j(\varphi)|\lesssim\min(1,t/\epsilon_j)$.
For $0<t\le1$, subadditivity yields $1\le\lceil1/t\rceil\omega(t)$, and for $1<t\le2$ monotonicity gives $\omega(t)\ge1$. Thus $t\le2\omega(t)$, and \eqref{eq:weights} gives
\[
 |\widetilde\Omega_\infty(\theta)-\widetilde\Omega_\infty(\varphi)|
 \le c_*\Big(t+C\tau\sum_{j\ge1}c_j\min(1,t/\epsilon_j)\Big)\le\omega(t)
\]
for sufficiently small dimensional $c_*>0$. Oddness gives zero mean.

\emph{Annular and principal value tests.} Let $R=2^L$. We restrict the first $h$ lattices to $B(0,5R)$ and in the other positions take smooth cutoffs $0\le\chi\le1$ supported there and equal to one on $B(0,3R)$.
For $|x|<R$ these restrictions do not affect the annulus $1<|{\vec y}|<R$. Replacing each atomic coordinate by its unit cube preserves the mass and changes a point by at most $\sqrt{md}$. On the $n$th shell, interior cubes cost $O(2^{-n})$ after summation by the gradient bound for $K_F$. The cubes meeting the two boundary spheres cost $O(2^{-n})$ by their volume. Oddness cancels the Lebesgue integral, leaving an $O(1)$ contribution from $F$. Hence \eqref{eq:rays} and \eqref{eq:weights} give
\[
 \int_{1<|{\vec y}|\le R}K_{\widetilde\Omega_\infty}({\vec y})\dd\mu_x({\vec y})
 \ge c\sum_{j\ge1}c_j\min(j,L)-C\ge c'S_L-C' .
\]
For small fixed $\eta>0$, the set of $x\in B(0,R)$ with $\dist(x,\Z^d)>\eta$ has measure at least $cR^d$. There $|y_1|>\eta$ bounds the inner integral by $O(1)$. The restricted measures give an outer tail of size $O(R^{-md}R^{md})$.

For fixed $L$ we smooth the atoms with nonnegative bumps of mass one and radii tending to zero below $\eta/2$. Then $|y_1|>\eta/2$. Boundary spheres are null in any continuous variables. For atoms alone, $\sum_{i=1}^m|x-u_i|^2=r^2$ confines $x$ to a sphere or a point. Both integrals thus converge a.e.\ on this set. We can make both errors at most one on a subset of measure at least $cR^d/2$.
Since only $L^1$ positions contain bumps, $\norm{f_i}_{p_i}\lesssim R^{d/p_i}$ even for $p_i=\infty$. For $\mathcal T_\Omega\in\{T_{\Omega,1,R},T_\Omega\}$ we obtain
\[
 \frac{\norm{\mathcal T_{\widetilde\Omega_\infty}(\vec f)}_{p,\infty}}
      {\prod_{i=1}^m\norm{f_i}_{p_i}}
 \gtrsim (cS_L-C)_+\frac{(c'R^d)^{1/p}}{R^{d/p}}\gtrsim(cS_L-C)_+ .
\]
The first test in \Propref{prop:grid} uses only positivity near the diagonal. It gives a constant lower bound for \eqref{eq:odd} and absorbs the error. Increasing $L$ gives \eqref{eq:lower-pv}.

\emph{The Lipschitz constraint.} For finite $M$ we use the modulus
\[
 \omega_M(t)\coloneqq\inf_{0\le u\le t}\{\omega(u)+2^M(t-u)\}.
\]
For $0\le s<t\le2$, replacing $u$ by $\min(u,s)$ gives $\omega_M(s)\le\omega_M(t)$. Restricting the infimum for $t$ to $u\le s$ gives $\omega_M(t)\le\omega_M(s)+2^M(t-s)$. Adding two candidates proves subadditivity. Choosing $u=0,t$ gives $\omega_M(t)\le\min\{\omega(t),2^Mt\}$.
For $t\ge 2^{-M}$ and $u\ge t/2$ we have $\omega(u)\ge\omega(t)/2$.
If $u<t/2$, the linear term is at least $1/2\ge\omega(t)/4$ since $\omega(2)\le2$.
Thus the sum for $\omega_M$ through $L$ dominates $S_{\min(L,M)}/4$.
In particular $\omega_M(1)\ge1/4$. The construction for $\omega_M/\omega_M(1)$, multiplied by $\omega_M(1)$, therefore satisfies the Lipschitz constraint and \eqref{eq:lower}. Choosing $L$ with $S_{\min(L,M)}\ge A_0/2$ gives \eqref{eq:lower-pv}. Rescaling by the original $\omega(1)$ restores both bounds.

\emph{A single tuple for the odd kernel.} Let $S_\infty=\infty$ and work first with $\omega(1)=1$. For $R_l=2^{L_l}$ divide the tests by $CR_l^{d/p_i}$ to make their norms at most one. Since $S_L\to\infty$, we can choose $L_l\uparrow\infty$ giving principal value above $2^{(m+1)l}R_l^{-d/p}$ on a set of measure at least $cR_l^d$.
Translate the tuples and sets to centers $z_l$ with the balls $B(z_l,10R_l)$ disjoint and locally finite. For the translated tests $f_{i,l}$ the sums $f_i=\sum_{l\ge1}2^{-l}f_{i,l}$ are smooth and have finite norms.
On the $l$th set every term other than the $l$th tuple involves some $u_i\in B(z_j,6R_j)$ with $j\ne l$, hence $|x-u_i|\ge10(R_l+R_j)-R_l-6R_j\ge R_l$. Since the functions are nonnegative, the absolute contribution of all other tuples is at most
\[
 C\sum_{j\ge0}(2^j R_l)^{-md}
 \prod_{i=1}^m\int_{|x-z|<2^{j+1}R_l} f_i(z)\dd z
 \lesssim\sum_{j\ge0}(2^jR_l)^{-d/p}\lesssim R_l^{-d/p}.
\]
\par\Needspace{4\baselineskip}
Local smoothness, \eqref{eq:zero}, and the tail bound give the principal value everywhere. The $l$th tuple contributes at least $2^{-ml}2^{(m+1)l}R_l^{-d/p}$. Restoring the original $\omega(1)$ gives
\[
 \norm{T_{\widetilde\Omega_\infty}(\vec f)}_{p,\infty}
 \gtrsim \omega(1)(2^l-C)_+(R_l^d)^{1/p}R_l^{-d/p}\longrightarrow\infty .\qedhere
\]
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proof of Lemma~\ref*{lem:weights}]{\texorpdfstring{Proof of \Lemref{lem:weights}}{Proof of Lemma~\ref*{lem:weights}}}
\begin{proof}
Let $g$ be the least concave majorant of $\omega$. Then $g(t)$ is the supremum of $\sum_{i=1}^N\lambda_i\omega(t_i)$ over all finite convex combinations with $\sum_{i=1}^N\lambda_i t_i=t$.
Increasing the $t_i$ shows that $g$ is nondecreasing, and for $t>0$ subadditivity gives
\[
 \sum_{i=1}^N\lambda_i\omega(t_i)\le\sum_{i=1}^N\lambda_i(1+t_i/t)\omega(t)=2\omega(t).
\]
Join the points $(\epsilon_j,g(\epsilon_j))$ by line segments and continue the resulting function $G$ constantly to the right of $\epsilon_1$. Set $G(0)=0$.
Write $b_0=0$ and let $b_j$ be the slope on $(\epsilon_{j+1},\epsilon_j)$. Then $c_j=\epsilon_j(b_j-b_{j-1})\ge0$. Integrating the slopes from zero gives
\[
  G(t)=\sum_{j\ge1}c_j\min(1,t/\epsilon_j)\le g(t)\le2\omega(t).
\]
At $t=1$ we get $\sum_{j\ge1}c_j\le2$. Summing the identities at $t=\epsilon_n$ gives
\[
 \sum_{n=1}^L g(\epsilon_n)=
 \sum_{j\ge1}c_j\left(\min(j,L)+\sum_{j<n\le L}2^{-30(n-j)}\right).
\]
The geometric sum in parentheses is at most one.
With $a=\lceil\log_2(1/c_0)\rceil$, monotonicity gives
\[
 \sum_{n=1}^L\omega(\epsilon_n)\le S_L\le a+30+30\sum_{n=1}^L\omega(\epsilon_n).
\]
Indeed each block starting at $a+30n$ contributes at most $30\omega(\epsilon_n)$. Since $\omega\le g\le2\omega$ and $\sum_{j\ge1} c_j\le2$, this proves \eqref{eq:weights}.
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proof of Lemma~\ref*{lem:rays}]{\texorpdfstring{Proof of \Lemref{lem:rays}}{Proof of Lemma~\ref*{lem:rays}}}
\begin{proof}
For every $n\ge1$, counting unit cubes gives
$\mu_x(\{|{\vec y}|\le2^n\})\lesssim 2^{nmd}$, hence $|I_{jn}(x)|\lesssim1$
uniformly in $j,n,x$. Now suppose $n\le4j$. Write $w=z+a$ and $v=z+b$
with $a,b\in\Z^2$. Here $|\vec y|\le2^n$ and $|v|\le C_0 2^j$. If $w\ne v$, then
\[
 \det(w,v)=\det(a,b)+(b_2-a_2)\sqrt2+(a_1-b_1)\sqrt3.
\]
At least one coefficient of a square root is nonzero. By the rational
linear independence of $1,\sqrt2,\sqrt3$, no conjugate vanishes.
In particular
\[
 \prod_{\sigma,\tau\in\{-1,1\}}
 \big(\det(a,b)+\sigma(b_2-a_2)\sqrt2+\tau(a_1-b_1)\sqrt3\big)
 \in\Z\setminus\{0\}.
\]
Each factor has absolute value at most $C2^{n+j}$. Therefore $|\det(w,v)|\gtrsim2^{-3(n+j)}$ and
\[
 \dist(-w/|{\vec y}|,[0,\infty)v)
 \ge\frac{|\det(w,v)|}{|{\vec y}||v|}\gtrsim 2^{-4(n+j)} .
\]
For $w=v$ the distance is $|w|/|{\vec y}|\gtrsim2^{-n}$. Both bounds exceed $\epsilon_j$ for our choice of $c_0$.
Thus $\psi_j({\vec y}/|{\vec y}|)\ge0$ for $n\le4j$, and it equals one for $n\le j$ since the ray through $w$ then belongs to $\Gamma_j$.
The measure of the $n$th shell is bounded below by $c2^{mdn}$ for all sufficiently large $n$, since replacing each atom by its unit cube changes the volume by at most $C2^{(md-1)n}$.

For $4j<n\le60j$ each contributing $w$ lies in a disk of radius $C2^n$ and a strip of width $C\epsilon_j2^n$ around one of at most $C2^{2j}$ lines.
Enlarging one strip by unit squares counts at most $C2^n(1+\epsilon_j2^n)$ lattice points.
For each $w$, two lattice coordinates are determined by the others, leaving mass at most $C2^{(md-2)n}$, including the continuous variables. Hence
\[
 \sum_{4j<n\le60j}|I_{jn}(x)|
 \lesssim 2^{2j}\sum_{4j<n\le60j}(2^{-n}+\epsilon_j)\lesssim1 .
\]
For $n>60j$, the Lebesgue integral vanishes by oddness. Spreading each atom over its unit cube as in \eqref{eq:grid-average} costs $C2^{-n}(1+\epsilon_j^{-1})$, summable uniformly in $j$. For a fixed large $n_0$, the shells $n_0\le n\le\min(j,L)$ each contribute at least $c>0$, and the total loss elsewhere is bounded. This proves \eqref{eq:rays}.
\end{proof}

\Needspace{10\baselineskip}

\section[Proof of Proposition~\ref*{prop:div}]{\texorpdfstring{Proof of \Propref{prop:div}}{Proof of Proposition~\ref*{prop:div}}}\label{sec:div}
For \Propref{prop:div} we sum periodic functions at successively smaller scales. \Lemref{lem:div-freeze} isolates one scale at a time. By \Lemref{lem:grid} the complete annuli contribute positive terms and the loss on the last annulus is summable.

Let $m\ge h$ and $S_\infty=\infty$. We fix $\Omega=\Omega_\infty$ from \eqref{eq:grid-kernel} with $\omega(1)=1$. Restoring the factor $\omega(1)>0$ preserves divergence.
Let $F_0=0$, $R_1=1/4$ and $\eta_n\coloneqq2^{-n-4}$ for $n\ge1$.
Given $F_{n-1}$ and $R_n$, set $\alpha_n\coloneqq2^{-n}\min\{\eta_n^d,R_n^{md}\}$. Since $S_J\to\infty$, there is an integer $J_n\ge1$ such that
\[
 \alpha_n^m S_{J_n}\ge1,\qquad
 \rho_n\coloneqq c_3 2^{-AJ_n}<\eta_n/4,\qquad A=2md+4 .
\]
Using \eqref{eq:grid-period}, define
\[
 t_n\coloneqq 2^{-J_n-1}R_n,\qquad G_n\coloneqq G_{t_n,J_n},\qquad
 F_n\coloneqq F_{n-1}+\alpha_n G_n .
\]
Each $G_n$ is smooth and periodic. Since $\norm{\nabla F_n}_\infty<\infty$, we may choose $R_{n+1}$ satisfying
\[
 0<R_{n+1}<\eta_nt_n/4,\qquad
 R_{n+1}(1+\norm{\nabla F_n}_\infty)\le 2^{-n-1}.
\]
In particular $R_n\downarrow0$. The construction of $F\coloneqq\sum_{n\ge1}\alpha_nG_n$ is independent of $\psi$ and $I$.

For any nonnegative Schwartz function $\psi$ and $I\subseteq\{1,\ldots,m\}$, write
\[
 f_i\coloneqq\begin{cases}\psi F,&i\in I,\\ \psi,&i\notin I,\end{cases}
 \qquad
 v_{i,n,x}(z)\coloneqq
 \begin{cases}
 \psi(x)\big(F_{n-1}(x)+\alpha_nG_n(z)\big),&i\in I,\\
 \psi(x),&i\notin I.
 \end{cases}
\]

\begin{lemma}\label{lem:div-freeze}
We have $F\in L^1_{\mathrm{loc}}(\R^d)$ and $\psi F\in L^1(\R^d)$.
For almost every $x$, all sufficiently large $n$, every $I$ and every $R_{n+1}\le u\le R_n$,
\begin{equation}\label{eq:div-freeze}
 \left|T_{\Omega,u,R_n}(\vec f)(x)
       -T_{\Omega,\max\{u,t_n\},R_n}(\vec v_{n,x})(x)\right|
 \le C_x 2^{-n},
 \qquad \vec v_{n,x}=(v_{1,n,x},\ldots,v_{m,n,x}).
\end{equation}
The constants $C_x$ may also depend on $m,d$ and $\psi$.
\end{lemma}

\Needspace{6\baselineskip}
\begin{proof}[Proof of \Propref{prop:div}]
Fix $\psi$ and $x\in\{\psi>0\}$ with $F(x)<\infty$ where \eqref{eq:div-freeze} holds uniformly in $u$ and $I$. For all $|I|\ge h$, all sufficiently large $n$ and $R_{n+1}\le u\le R_n$, we claim that
\begin{equation}\label{eq:div-gain}
 T_{\Omega,u,R_n}(\vec f)(x)
 \ge c\psi(x)^m\one_{\{u\le t_n\}}-C_x2^{-n}.
\end{equation}
For $P\subseteq I$ let $g_i^P=G_n$ if $i\in P$ and $g_i^P=1$ otherwise. With $w=\max\{u,t_n\}$ and $0^0=1$, we have
\begin{align*}
 T_{\Omega,w,R_n}(\vec v_{n,x})(x)
 &=\psi(x)^m\sum_{P\subseteq I}F_{n-1}(x)^{|I|-|P|}\alpha_n^{|P|}
                      T_{\Omega,w,R_n}(\vec g^P)(x).
\end{align*}
Every term uses the same joint annulus with $t_n\le w\le R_n=2^{J_n+1}t_n$.
The empty term vanishes by cancellation. In \eqref{eq:grid-tail}, the total loss from the other terms is bounded by
\[
 C\psi(x)^m\sum_{\varnothing\ne P\subseteq I}
       F_{n-1}(x)^{|I|-|P|}\alpha_n^{|P|}
 \le C_x\alpha_n\le C_x 2^{-n}
\]
since $0\le F_{n-1}(x)\le F(x)$.
If $u\le t_n$, then $w=t_n$ and the positive term in \eqref{eq:grid-tail} for $P=I$ contributes
\[
 c\psi(x)^m\alpha_n^{|I|}S_{J_n}
 \ge c\psi(x)^m\alpha_n^mS_{J_n}\ge c\psi(x)^m .
\]
Together with \eqref{eq:div-freeze} this proves \eqref{eq:div-gain}.

Fix $n_0=n_0(x)$ valid in \eqref{eq:div-gain} for all $|I|\ge h$. Since both $\psi F$ and $\psi$ are integrable, for every $a>0$ we have
\[
 \int_{|\vec y|>a}|K_\Omega(\vec y)|\prod_{i=1}^m f_i(x-y_i)\dd\vec y
 \le a^{-md}\norm\Omega_\infty\prod_{i=1}^m\norm{f_i}_1 .
\]
Since $R_{n+1}<t_n$, every complete annulus gives the gain in \eqref{eq:div-gain}. For $N\ge n_0$ and $R_{N+1}\le\epsilon\le R_N$, the last annulus loses at most $C_x2^{-N}$. For all admissible $I$, \eqref{eq:localdiv} follows from
\begin{align*}
 T_{\Omega,\epsilon}(\vec f)(x)
 &=T_{\Omega,R_{n_0}}(\vec f)(x)
   +\sum_{n=n_0}^{N-1}T_{\Omega,R_{n+1},R_n}(\vec f)(x)
   +T_{\Omega,\epsilon,R_N}(\vec f)(x)\\*
 &\ge T_{\Omega,R_{n_0}}(\vec f)(x)
       +c\psi(x)^m(N-n_0)-C_x\sum_{n=n_0}^N2^{-n}\\*
 &\ge c\psi(x)^m(N-n_0)-C'_x \longrightarrow +\infty \qquad(\epsilon\downarrow0).\qedhere
\end{align*}
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proof of Lemma~\ref*{lem:div-freeze}]{\texorpdfstring{Proof of \Lemref{lem:div-freeze}}{Proof of Lemma~\ref*{lem:div-freeze}}}
\begin{proof}
We remove the terms after $n$, freeze $F_{n-1}$ and $\psi$ at $x$, and estimate the part below $t_n$. We bound each error uniformly in $u$ before passing to the limit.

\emph{The tail of the series.} Every period cube of $G_n$ has mass $t_n^d$. A unit cube meets at most $C_dt_n^{-d}$ such cubes, whence $F\in L^1_{\mathrm{loc}}(\R^d)$ by monotone convergence. Rapid decay gives
\[
 \norm{\psi G_n}_1\lesssim
 \sum_{v\in\Z^d}\sup_{z\in v+[0,1]^d}|\psi(z)|\lesssim_\psi1,\qquad
 \norm{\psi F}_1\lesssim_\psi\sum_{n\ge1}\alpha_n<\infty .
\]
On $u<|\vec y|<R_n$ with $u\ge R_{n+1}$, replacing $F$ by $F_n$ one factor at a time costs at most
\[
 C_\psi R_{n+1}^{-md}\norm{\psi(F-F_n)}_1
 \lesssim_\psi R_{n+1}^{-md}\sum_{\ell>n}2^{-\ell}R_\ell^{md}
 \lesssim_\psi 2^{-n},
\]
since the other functions have uniformly bounded $L^1$ norms.

For each bounded ball $B$, counting points of $t_n\Z^d$ gives
\[
 \sum_{n\ge1}|\{x\in B:\dist(x,t_n\Z^d)<\eta_n t_n\}|
 \lesssim_B\sum_{n\ge1}\eta_n^d<\infty .
\]
By the Borel--Cantelli lemma and a countable exhaustion by balls, almost every $x$ satisfies $F(x)<\infty$ and $\dist(x,t_n\Z^d)\ge\eta_n t_n$ for all large $n$.
This exceptional set is independent of $u$ and $I$. At the remaining points $\rho_n<\eta_n/4$ gives $G_n=0$ on $B(x,\eta_nt_n/2)$ for all large $n$.
Counting period cubes yields
\begin{equation}\label{eq:div-mass}
 \int_{B(x,2r)}G_n(z)\dd z\lesssim
 \begin{cases}
 r^d,&r\ge t_n,\\
 t_n^d,&\eta_nt_n/4\le r<t_n,\\
 0,&0<r<\eta_n t_n/4 .
 \end{cases}
\end{equation}
Consequently
\[
 \sup_{r>0}r^{-d}\int_{B(x,2r)}\alpha_nG_n(z)\dd z
 \lesssim\alpha_n\eta_n^{-d}\le2^{-n}.
\]

\emph{Freezing the earlier terms.} We compare the functions containing $F_n$ with $v_{i,n,x}$.
For $r=2^{-j}R_n$, $j\ge1$, and $z\in B(x,2r)$,
\begin{align*}
 0\le F_{n-1}(z)&\le F(x)+R_n\norm{\nabla F_{n-1}}_\infty\le F(x)+2^{-n},\\
 |\psi(z) F_n(z)-v_{i,n,x}(z)|
 &\le |\psi(z)-\psi(x)| F_n(z)
       +\psi(x)|F_{n-1}(z)-F_{n-1}(x)|\qquad(i\in I).
\end{align*}
For $i\notin I$ the difference is simply $|\psi(z)-\psi(x)|$.
By the mean value theorem and \eqref{eq:div-mass}, each difference has integral over $B(x,2r)$ at most $C_xr^{d+1}(1+\norm{\nabla F_{n-1}}_\infty)$, while each unchanged factor has integral at most $C_xr^d$.
On $\max\{r,u\}<|\vec y|<2r$, the kernel is bounded by $Cr^{-md}$. The power of $r$ left in each term is $r^{-md}r^{d+1}r^{d(m-1)}=r$. Summing the errors gives
\[
 C_x(1+\norm{\nabla F_{n-1}}_\infty)\sum_{j\ge1}2^{-j}R_n\le C_x2^{-n}.
\]

\emph{The part below the period.} When $u<t_n$, it remains to discard $u<|\vec y|<t_n$ for the functions $v_{i,n,x}$.
In the product expansion the constant term integrates to zero over the entire annulus by cancellation.
For a term with $s\ge1$ grid factors, the contribution of a shell $r<|\vec y|<2r$, $r\le t_n/2$, vanishes if $r<\eta_n t_n/4$.
Otherwise \eqref{eq:div-mass} bounds its absolute integral by $C_xr^{-md}(\alpha_nt_n^d)^sr^{d(m-s)}$. Hence the sum over the retained shells, including the shell cut by $u$, is at most
\[
 C_x\sum_{\substack{r=2^{-j}t_n,\ j\ge1\\r\ge\eta_n t_n/4}}
       \big(\alpha_n(t_n/r)^d\big)^s
 \lesssim_x (\alpha_n\eta_n^{-d})^s\le2^{-n}.
\]
All three bounds hold on the same set of full measure for every $R_{n+1}\le u\le R_n$ and every $I$. Their sum proves \eqref{eq:div-freeze}.
\end{proof}

\Needspace{10\baselineskip}

\section[Proof of Proposition~\ref*{prop:line}]{\texorpdfstring{Proof of \Propref{prop:line}}{Proof of Proposition~\ref*{prop:line}}}\label{sec:line}
For $d=1$ and $m=2$ we prove the equivalences and the necessary growth of the lower cutoff in \Propref{prop:line}.
\Lemref{lem:sequence} compares the scales in (i) and (ii), while \Lemref{lem:integer} connects (iii) to the continuous estimates.
The cutoff obstruction follows from \eqref{eq:latlower}. Separately, \Lemref{lem:sep} distinguishes the two conditions in \Probref{prob:line}.

Recall $s_j=2^j$, $M_j=2^{s_j}$, $L_j=2^{M_j^2}$, and $W(u)=\omega(e^{-e^u})$.
All logarithms are natural. Since $W$ is nonincreasing, \eqref{eq:line-V} gives
\begin{align*}
 \tfrac32 s_j^2 W(s_{j+1})^2
 &\le \int_{s_j}^{s_{j+1}}uW(u)^2\dd u\le \tfrac32 s_j^2 W(s_j)^2,\\
 \omega(1)+V_0(\omega)^{1/2}
 &\eqsim\omega(1)+\norm{(s_j W(s_j))_{j\ge0}}_{\ell^2}.
\end{align*}
The term $\omega(1)$ controls the first sample $W(1)$. We retain the rearrangement sum $\mathcal A$ of \eqref{eq:line-A}.

\begin{lemma}\label{lem:sequence}
Let $b_i\ge0$ for $i\ge0$. If $0\le c_j\le\sum_{i\ge0}2^{-|i-j|}b_i$ for every $j\ge0$, then
\[
 \norm c_{\ell^2}\le3\norm b_{\ell^2}
 \qquad\text{and}\qquad
 \mathcal A(c)\lesssim \norm b_{\ell^2}+\mathcal A(b).
\]
\end{lemma}
\begin{lemma}\label{lem:sep}
There exists a concave modulus with $V_0<\infty$ and $\mathfrak R=\infty$.
\end{lemma}

Let $P$ be a real mean-zero Lipschitz function on $\Sph^1$, and recall that $\mathcal W(P)$ is the full $L^1\times L^1\to L^{1/2,\infty}$ quasi-norm of $T_P^{**}$.
For an integer $R\ge1$, let $C_R(P)$ be the least $C$ such that
\begin{equation}\label{eq:settest}
 \left\|\sup_{\substack{a,b\in\mathbb N\\R\le a<b}}|T^\Z_{P,a,b}(\one_E,\one_F)|\right\|_{\ell^{1/2,\infty}}
 \le C N^2
\end{equation}
for all finite disjoint $E,F\subseteq\Z$ with $\#E=\#F=N\ge1$.

For comparison we record a second test, which allows repetitions but requires distance from both boundaries.
Fix $A\ge\norm P_\infty+\Lip(P)$ and two nonempty integer lists $(u_i)_{i=1}^s$ and $(v_k)_{k=1}^t$.
For $z\in\Z$ write $\vec y_{ik}(z)\coloneqq(z-u_i,z-v_k)$.
At a rational height $\lambda>0$ we count $z$ if some integers $1\le a<b$ satisfy
\begin{equation}\label{eq:margin}
 \min_{i,k}\dist(|\vec y_{ik}(z)|,\{a,b\})>2,\qquad
 \left|\frac1{st}\sum_{a<|\vec y_{ik}(z)|<b}K_P(\vec y_{ik}(z))\right|>
 \lambda+\frac{8A}{a^3}.
\end{equation}
The choice of radii may depend on $z$. Let $C_{\rm mar}(P,A)$ be the supremum of $\lambda$ times the square of the number of counted points over all lists and heights.

\begin{lemma}\label{lem:integer}
For every integer $R\ge1$ and every $A\ge\norm P_\infty+\Lip(P)$,
\begin{align}
 \mathcal W(P)&\lesssim C_R(P)\lesssim
 \mathcal W(P)+\norm P_\infty+R^{-1}\Lip(P),\label{eq:scale-transfer}\\
 \mathcal W(P)&\eqsim C_{\rm mar}(P,A).\label{eq:integer}
\end{align}
The constants are absolute.
\end{lemma}
\Needspace{6\baselineskip}
\begin{proof}[Proof of \Propref{prop:line}]
We prove (i) $\Leftrightarrow$ (ii) and (i) $\Rightarrow$ (iii) $\Rightarrow$ (ii), then derive the necessary growth of the cutoff in \eqref{eq:disjoint}.

\emph{From (i) to (ii).}
For a nonzero sequence of nonnegative coefficients supported on $0\le j\le J$, let
\[
 \omega_*(t)\coloneqq 2\sum_{j=0}^J a_j\min(1,L_j t),\qquad
 \omega_*(1)=2\sum_{j=0}^J a_j
 \le 2\Big(\sum_{j\ge0}4^{-j}\Big)^{1/2}\norm{(s_ja_j)_j}_{\ell^2}.
\]
The size and Lipschitz bounds in \eqref{eq:line-block} give
$|P_j(\theta)-P_j(\varphi)|\le\min(2,L_j|\theta-\varphi|)$.
Thus $\sum_{j=0}^J a_jP_j\in\cC_{\omega_*}$.
For $s_k\ge4s_j$ we have $\log L_j=(\log 2)4^{s_j}\le e^{s_k}/2$. Consequently
\begin{align*}
 s_k\min(1,L_j e^{-e^{s_k}})&\le
 \begin{cases}
 s_k,&s_k<4s_j,\\
 s_k\exp(-e^{s_k}/2),&s_k\ge4s_j
 \end{cases}
 \ \lesssim 2^{-|j-k|}s_j,\\
 s_k\omega_*(e^{-e^{s_k}})&\lesssim\sum_{j=0}^J2^{-|j-k|}s_j a_j .
\end{align*}
By (i), the integral comparison and \Lemref{lem:sequence},
\[
 \mathcal W\Big(\sum_{j=0}^J a_jP_j\Big)
 \lesssim B_0(\omega_*)\lesssim
 \norm{(s_ja_j)_j}_{\ell^2}+\mathcal A((s_ja_j)_j).
\]
This proves (ii) from (i) using only the size and Lipschitz bounds in \eqref{eq:line-block}.

\emph{From (ii) to (i).} Suppose (ii) holds and $\Omega\in\cC_\omega$ with $B_0(\omega)<\infty$.
Fix an even nonnegative $\phi\in C_c^\infty((-1,1))$ of integral one. With $\Omega$ extended periodically in the angle, let
\[
 \delta_j\coloneqq2^{-M_j},\quad
 \phi_\delta(t)\coloneqq\delta^{-1}\phi(t/\delta),\quad
 H_j(\theta)\coloneqq\int_\R\Omega(\theta-t)\phi_{\delta_j}(t)\dd t,
 \quad D_j\coloneqq H_{j+1}-H_j .
\]
Since $\int_\R\phi_\delta'(t)\dd t=0$, $M_{j+1}=M_j^2$, and arc length on the shorter arc is at most $\pi/2$ times chordal distance,
\begin{align*}
 \norm{H_j-\Omega}_\infty&\le\omega(\delta_j),\qquad
 \norm{H_j'}_\infty\le\delta_j^{-1}\norm{\phi'}_1\omega(\delta_j),\\
 \norm{D_j}_\infty&\le2\omega(\delta_j),\qquad
 \Lip(D_j)\lesssim L_j\omega(\delta_j).
\end{align*}
The function $\Phi_j(t)\coloneqq\int_{-\infty}^t(\phi_{\delta_{j+1}}-\phi_{\delta_j})(v)\dd v$
is odd, supported in $[-\delta_j,\delta_j]$, and bounded by one.
Hence $\int_\R\Phi_j(t)\dd t=0$ and
\begin{align*}
 (\Omega*\Phi_j)'&=D_j,\\
 \norm{\Omega*\Phi_j}_{L^1(0,2\pi)}
 &\le\int_0^{2\pi}\int_{-\delta_j}^{\delta_j}
 |\Omega(\theta-t)-\Omega(\theta)|\,|\Phi_j(t)|\dd t\dd\theta
 \le4\pi\delta_j\omega(\delta_j).
\end{align*}
For $a_j=C\omega(\delta_j)$ with $C$ sufficiently large, $P_j=D_j/a_j$ and $Q_j=(\Omega*\Phi_j)/a_j$ therefore satisfy \eqref{eq:line-block}, since $\delta_j\le2^{-M_j/4}$. All $\omega(\delta_j)$ are positive by subadditivity and $\omega(1)>0$.
For $j\ge2$, $\log(M_j\log 2)\ge s_j/4=s_{j-2}$, whence
\[
 s_j a_j\le4C s_{j-2}W(s_{j-2}),\qquad
 \norm{(s_j a_j)_j}_{\ell^2}+\mathcal A((s_j a_j)_j)\lesssim B_0(\omega).
\]
For $j\ge2$ the shift by two costs a factor of four in the convolution of \Lemref{lem:sequence}. The first two terms contribute $O(\omega(1))$.

Cancellation gives $\norm{H_0}_\infty+\Lip(H_0)\lesssim\omega(1)$.
Splitting one level set at half height, we obtain from \eqref{eq:up-endpoint} for $H_0$ and (ii) for the sum
\[
 \mathcal W(H_N)\lesssim\mathcal W(H_0)+
 \mathcal W\Big(\sum_{j=0}^{N-1}D_j\Big)\lesssim B_0(\omega).
\]
For $0<a<b<\infty$ and $f,g\in L^1(\R)$, we have
\begin{align*}
 |T_{H_N-\Omega,a,b}(f,g)(x)|
 &\le a^{-2}\omega(\delta_N)\norm{f}_1\norm{g}_1\longrightarrow0,\\
 T_\Omega^{**}(f,g)(x)&\le\liminf_{N\to\infty}T_{H_N}^{**}(f,g)(x).
\end{align*}
Fatou's lemma on strict level sets proves (i).

\emph{From (i) to (iii).}
Under (i), we can also test piecewise linear kernels. For $P_j\in\mathcal P_j$ the slope on each arc is at most $8L_j/(2\pi)$. The chordal Lipschitz seminorm is therefore at most $2L_j$, and $\norm{P_j}_\infty\le2$.
The modulus estimate from (i) to (ii) applies to $P_j/2$ without a primitive condition. With $P=\sum_{j=0}^J a_jP_j$, \Lemref{lem:integer} gives
\begin{align*}
 C_{L_J}(P)&\lesssim\mathcal W(P)+\sum_{j=0}^J a_j(1+L_j/L_J)\\
 &\lesssim \norm{(s_ja_j)_j}_{\ell^2}+\mathcal A((s_ja_j)_j),
\end{align*}
by $L_j\le L_J$ for $j\le J$ and the bound for $\omega_*(1)$. Thus (i) implies \eqref{eq:disjoint}.

\emph{From (iii) to (ii).}
For $P_j\in\mathcal P_j$ and nonnegative rational $a_j$, (iii) and \eqref{eq:scale-transfer} give \eqref{eq:target} with $J$ the last index for which $a_J>0$.
The zero sum is trivial. For fixed finite support the right side is continuous in the coefficients, and every annular integral converges under coefficientwise limits.
Fatou's lemma thus gives the same bound for real $a_j\ge0$.
Suppose now that the functions $P_j$ satisfy \eqref{eq:line-block}.
Rounding the vertex values to the nearest multiples of $1/L_j$ gives integers $b_r$ with
\[
 |b_r|\le L_j,\qquad |b_{r+1}-b_r|\le L_j^2(2\pi/L_j^2)+1<8.
\]
After linear interpolation and subtraction of the mean, the resulting $\widetilde P_j\in\mathcal P_j$ and the error $U_j\coloneqq P_j-\widetilde P_j$ satisfy
\begin{align*}
 \norm{U_j}_\infty&\le2(2\pi+1/2)/L_j,\qquad
 \Lip(U_j)\le3L_j,\\
 B(U_j)&\lesssim L_j^{-1}+\sum_{r\ge0}\min(L_j^{-1},L_j2^{-r})
 \lesssim (1+\log L_j)/L_j .
\end{align*}
Here $B$ denotes the supremum norm plus the dyadic sum of the modulus in \Secref{sec:upper}. Since $B(\sum_{j=0}^J a_jU_j)\lesssim\sum_{j=0}^J a_j$, the estimate \eqref{eq:up-endpoint} for the entire error and one splitting of the level set give
\begin{align*}
 \mathcal W\Big(\sum_{j=0}^J a_jP_j\Big)
 &\lesssim\mathcal W\Big(\sum_{j=0}^J a_j\widetilde P_j\Big)+
 \mathcal W\Big(\sum_{j=0}^J a_jU_j\Big)\\
 &\lesssim \norm{(s_ja_j)_j}_{\ell^2}+\mathcal A((s_ja_j)_j).
\end{align*}
This proves (iii) $\Rightarrow$ (ii) and completes the equivalence.
By \eqref{eq:integer}, the same argument works with \eqref{eq:margin} in place of \eqref{eq:settest}. Thus (iii) is equivalent to the uniform bound for $C_{\rm mar}(P,A)$ by the right side of \eqref{eq:target} over the same data, with $A=\sum_{j=0}^J a_j(2+2L_j)$.

\emph{A necessary lower bound on the test radius.}
For $J\ge1$ let $\omega(t)\coloneqq\min(1,L_J t)$. Then $S_{M_J^2}=1+M_J^2$.
With $L=M=M_J^2$ in \eqref{eq:latlower}, we obtain a kernel $\Omega$ of Lipschitz seminorm at most $L_J$ and disjoint sets $E,F$ of size $N$ such that
\[
 \|T^\Z_{\Omega,1,L_J}(\one_E,\one_F)\|_{\ell^{1/2,\infty}}
 \gtrsim (1+M_J^2)N^2 .
\]
The mean-zero condition gives $\norm\Omega_\infty\le1$. Rounding as above gives $P_J\in\mathcal P_J$ with $\norm{\Omega-P_J}_\infty\lesssim L_J^{-1}$.
For $r\ge1$, $x\in Q_z$, and $G\in\{E,F\}$, we have
\[
 \sum_{\substack{u\in\Z\\|z-u|\le2r}}\one_G(u)
 \le\int_{x-3r}^{x+3r}\widetilde{\one_G}(w)\dd w
 \lesssim r\cM(\widetilde{\one_G})(x).
\]
For $1\le R_J<L_J$ we split $(1,L_J)$ at $R_J$, placing the sphere of radius $R_J$ in the inner part.
On each shell $r<|\vec y|\le2r$, the size bound cancels the two factors of $r$ above. Thus \eqref{eq:maxprod} gives
\begin{align*}
 \norm{T^\Z_{\Omega-P_J,1,L_J}(\one_E,\one_F)}_{\ell^{1/2,\infty}}
 &\lesssim N^2(1+\log L_J)/L_J,\\
 \norm{(T^\Z_{P_J,1,L_J}-T^\Z_{P_J,R_J,L_J})(\one_E,\one_F)}_{\ell^{1/2,\infty}}
 &\lesssim N^2\log(2R_J),
\end{align*}
where $\norm{P_J}_\infty\le2$. Splitting the level set into three parts and dividing by $N^2$ yields
\[
 \log L_J\eqsim M_J^2\lesssim
 (1+\log L_J)/L_J+\log(2R_J)+C_{R_J}(P_J).
\]
If $P_J=0$, then $C_{R_J}(P_J)=0$. Otherwise the assumed replacement test with $a_J=1$ and all other coefficients zero gives $C_{R_J}(P_J)\lesssim s_J$, since the rearrangement term is $(\log 2)s_J$ for $s_J\ge10$. As $s_J/M_J^2\to0$, we obtain $\log(2R_J)\gtrsim\log L_J$ for all sufficiently large $J$. For $R_J\ge L_J$ this lower bound is immediate.
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proofs of Lemma~\ref*{lem:sequence} and Lemma~\ref*{lem:sep}]{\texorpdfstring{Proofs of \Lemref{lem:sequence} and \Lemref{lem:sep}}{Proofs of Lemma~\ref*{lem:sequence} and Lemma~\ref*{lem:sep}}}
The $\ell^2$ bound in \Lemref{lem:sequence} holds even when $\mathcal A(b)=\infty$. Only this bound is used in \Lemref{lem:sep}.

\begin{proof}[Proof of \Lemref{lem:sequence}]
Extending $b$ by zero at negative indices, we obtain
\[
 \norm c_{\ell^2}\le\Big(\sum_{v\in\Z}2^{-|v|}\Big)\norm b_{\ell^2}=3\norm b_{\ell^2}.
\]
For the second bound, the indices with $s_j<10$ form one additional interval contributing $O(\norm b_{\ell^2})$. On each interval the sum of the largest $n$ entries is subadditive, and
\[
 \sup_{n\ge1}\log(1+n)b^*_{\ell,n}
 \eqsim\sup_{n\ge1}\frac{\log(1+n)}n\sum_{r=1}^n b^*_{\ell,r}
\]
since $\sum_{r=1}^n1/\log(1+r)\lesssim n/\log(1+n)$ by splitting at $\sqrt n$.
Translation by $v\in\Z$ moves at most $|v|$ indices out of each source interval. Its translate therefore meets at most $1+|v|$ target intervals among the nonnegative indices. Each piece contributes at most the supremum on the right for its source interval.
Subadditivity for finite sums followed by monotone convergence yields
\[
 \mathcal A(c)\lesssim\sum_{v\in\Z}2^{-|v|}(1+|v|)
 \big(\norm b_{\ell^2}+\mathcal A(b)\big)
 \lesssim \norm b_{\ell^2}+\mathcal A(b).\qedhere
\]
\end{proof}

\Needspace{7\baselineskip}

\begin{proof}[Proof of \Lemref{lem:sep}]
For each $\ell\ge1$ choose $s_{j_\ell}\in[T_\ell,2T_\ell)$, set
$\tau_\ell=\exp(-\exp s_{j_\ell})$, and define
\[
 \omega(t)\coloneqq \sum_{\ell\ge1}\frac{\min(1,t/\tau_\ell)}{\ell\,s_{j_\ell}}.
\]
Since $s_{j_\ell}\ge T_\ell$ and $T_{\ell+1}>2T_\ell$, the series converges uniformly. Its sum is nondecreasing, concave and zero at zero, hence a modulus. The indices $j_\ell$ lie in distinct rearrangement intervals. Therefore
\[
 s_{j_\ell}W(s_{j_\ell})\ge1/\ell,\qquad
 \mathfrak R(\omega)\ge(\log 2)\sum_{\ell\ge1}1/\ell=\infty .
\]
For $j\le j_\ell$ the $\ell$th term in $s_jW(s_j)$ is $2^{j-j_\ell}/\ell$. For $j>j_\ell$ the inequality $e^{s_j}-e^{s_{j_\ell}}\ge2\log(s_j/s_{j_\ell})$ gives $(s_j/s_{j_\ell})\exp(e^{s_{j_\ell}}-e^{s_j})\le 2^{j_\ell-j}$. Thus
\[
 s_j W(s_j)\le\sum_{\ell\ge1}2^{-|j-j_\ell|}/\ell .
\]
Setting $b_{j_\ell}=1/\ell$ and $b_i=0$ otherwise, we obtain from the first inequality of \Lemref{lem:sequence} alone
$\norm{(s_j W(s_j))_j}_{\ell^2}\le 3(\sum_{\ell\ge1}\ell^{-2})^{1/2}$.
The integral comparison at the beginning of \Secref{sec:line} now yields $V_0(\omega)<\infty$.
\end{proof}

\Needspace{7\baselineskip}
\subsection[Proof of Lemma~\ref*{lem:integer}]{\texorpdfstring{Proof of \Lemref{lem:integer}}{Proof of Lemma~\ref*{lem:integer}}}
\begin{proof}
\emph{Upper bounds for the two tests.}
Taking $m=2$, $d=1$, and $L=\infty$ in \eqref{eq:cells}, we have, for $x\in Q_z$,
\begin{align*}
 \sup_{\substack{a,b\in\mathbb N\\R\le a<b}}|T^\Z_{P,a,b}(\one_E,\one_F)(z)|
 &\le T_P^{**}(\widetilde{\one_E},\widetilde{\one_F})(x)\\
 &\quad+C\big(\norm P_\infty+\Lip(P)/R\big)
 \cM(\widetilde{\one_E})(x)\cM(\widetilde{\one_F})(x).
\end{align*}
The two extensions have integral $N$. By \eqref{eq:maxprod} the upper bound in \eqref{eq:scale-transfer} follows.

For \eqref{eq:margin} let $f,g$ be the two empirical probabilities convolved with a nonnegative smooth probability density supported in $(-1/8,1/8)$. For $x\in Q_z$, each vector $\vec y_{ik}(z)$ moves by at most $5\sqrt2/8<1$. The margin preserves every annular indicator. Each contributing segment $[y,v]$ stays outside the ball of radius $a$. Hence
\[
 |K_P(v)-K_P(y)|
 \le\frac{2\norm P_\infty+\Lip(P)}{a^3}|v-y|
 \le\frac{2A}{a^3}.
\]
Indeed the direction map has derivative of norm at most $1/a$ along that segment.
For every counted $z$, averaging the errors gives
\[
 |T_{P,a,b}(f,g)(x)|>\lambda+(8A-2A)/a^3\ge\lambda
 \qquad(x\in Q_z).
\]
Since these half-open intervals are disjoint and have length one, $C_{\rm mar}(P,A)\le\mathcal W(P)$.

\emph{Recovering the continuous bound.}
For probabilities $\mu_1,\mu_2$, \eqref{eq:ann} integrates $K_P(x-u,x-v)$ over $a<|(x-u,x-v)|<b$ against $\dd\mu_1(u)\dd\mu_2(v)$. First take empirical probabilities on rational points, with $N$ atoms each after repetition.
For each positive rational $\lambda$ let $O$ consist of those real $x$ where an annular integral against the two probabilities exceeds $\lambda$ in modulus and both radii avoid all pair distances.
An open annulus can be shrunk slightly to exclude boundary ties without changing the finite sum, and the radii can then be chosen rational.
Thus $O$ is open and equals the strict maximal level set.

Fix a nonempty compact $K\subseteq O$. A finite cover by neighborhoods gives finitely many rational pairs of radii, a common radial margin $\rho>0$ at both boundaries and a common excess $\delta>0$ over $\lambda$.
Choose a sufficiently large common multiple $q$ of all denominators of atoms and radii. Let
\[
 Z_q\coloneqq\{z\in\Z:Q_z\cap qK\ne\varnothing\},\qquad \#Z_q\ge q|K|.
\]
For the test \eqref{eq:settest} we move the $2N$ dilated atoms by integer offsets of size at most $2N$ to make them all distinct. This is possible successively since fewer than $2N$ sites are occupied at each step.
Denote the two resulting sets by $E,F$.
In the original coordinates each atom has moved by at most $2N/q$ and the observation point by at most $1/(2q)$.
For all sufficiently large $q$, $q\rho-\sqrt2(2N+1/2)>2$ preserves every annular indicator.
Uniform continuity on the finitely many closed annuli away from zero and homogeneity give, for each $z\in Z_q$ and a suitable pair $(a,b)$ from the cover,
\[
 qa\ge R,\qquad
 \frac{q^2}{N^2}|T^\Z_{P,qa,qb}(\one_E,\one_F)(z)|>\lambda+\delta/2.
\]
For \eqref{eq:margin} we keep the repeated atoms. Their dilated radial margins exceed $2$ and $\delta/(2q^2)>8A/(qa)^3$ for all sufficiently large $q$. The test at rational height $\lambda/q^2$ counts every $z\in Z_q$.
For \eqref{eq:settest} the unnormalized threshold is $\lambda N^2/q^2$. Thus the two tests give
\[
 \lambda |K|^2\le\frac{\lambda}{q^2}(\#Z_q)^2
 \le\min\{C_R(P),C_{\rm mar}(P,A)\}.
\]
Inner regularity gives the same estimate for $O$.

Two nonnegative $L^1$ probability densities are weak limits of empirical probabilities on rational points, by truncation and approximation of interval masses by rational weights.
Their product measures converge weakly as well, by tightness and uniform approximation on compact rectangles by finite sums of products.
For fixed $x$ and rational radii the integrand is bounded, and its discontinuities lie on two circles of limiting product measure zero. Each corresponding annular integral therefore converges.
Absolute continuity in the radii for the limiting densities now gives
\[
 T_P^{**}(f,g)(x)\le\liminf_{n\to\infty}T_P^{**}(\mu_{1,n},\mu_{2,n})(x)
\]
for the empirical approximants $\mu_{1,n},\mu_{2,n}$.
Fatou's lemma on strict level sets and approximation of $\lambda$ from above by rationals yield
\[
 \lambda\big|\{x:T_P^{**}(f,g)(x)>\lambda\}\big|^2
 \le\min\{C_R(P),C_{\rm mar}(P,A)\}\qquad(\lambda>0).
\]
For arbitrary $L^1$ functions, taking the positive and negative parts of the real and imaginary components yields at most sixteen pairs of nonnegative functions. Homogeneity and a union of level sets at height $\lambda/16$ give the lower bounds in \eqref{eq:scale-transfer} and \eqref{eq:integer}.
\end{proof}

\Needspace{15\baselineskip}
\appendix
\section{A discrete comparison}
For counting measure on $\Z^d$, \Propref{prop:upper} and \Propref{prop:grid} yield the following estimate.
Its proof is given in \Subsecref{sec:appproof}.
For $z\in\Z^d$ and integers $1\le a<b$, define
\begin{equation}\label{eq:lattice}
 T^{\Z}_{\Omega,a,b}(\vec f)(z)\coloneqq
 \sum_{\substack{\vec y\in\Z^{md}\\a<|\vec y|<b}}
 K_\Omega(\vec y)\prod_{i=1}^m f_i(z-y_i).
\end{equation}

\begin{theorem}[Auxiliary discrete estimate]\label{th:lattice}
Assume \eqref{eq:p} in any dimension $d\ge1$. For $L,M$ as in \Thmref{th:finite}, the least $C$ such that
\begin{equation}\label{eq:latbound}
 \left\|\sup_{\substack{a,b\in\mathbb N,\ 1\le a<b\\ b/a\le2^L}}
 |T^{\Z}_{\Omega,a,b}(\vec f)|\right\|_{\ell^{p,\infty}}
 \le C\prod_{i=1}^m\norm{f_i}_{\ell^{p_i}}
 \qquad(\Omega\in\cC_{\omega,M},\ f_i\in\ell^{p_i}(\Z^d))
\end{equation}
satisfies $C\eqsim_{m,d}S_{\min\{L,M\}}$.
For each $M$, one even permutation-invariant kernel gives the matching lower bound for $T^{\Z}_{\Omega,1,2^L}$ for all $L$ and all tuples in \eqref{eq:p}.
When $m=2$ and $d=1$, the lower bound for $\ell^1\times\ell^1\to\ell^{1/2,\infty}$ holds even on indicators of disjoint finite sets of equal size.
The maximal estimate over all integer radii $1\le a<b$ holds for every $\Omega\in\cC_\omega$ if and only if $S_\infty<\infty$.
\end{theorem}

The inner radius in \eqref{eq:latbound} can start at one. The test in \Propref{prop:line} starts at a scale determined by the kernel.
Even in the bilinear case, a lower bound obtained at unit scale does not decide \Probref{prob:line}.
\par\bigskip
\noindent{\bf Funding }
Not applicable.
\medskip

\noindent{\bf Data Availability} This manuscript has no associated data.

\medskip
\noindent{\bf\Large Declarations}\par
\nopagebreak[4]
\medskip
\nopagebreak[4]

\noindent\textbf{Conflicts of Interest}\space The author declares no conflicts of interest.

\medskip
\Needspace{17\baselineskip}\noindent\textbf{AI Use}\par
\noindent\textit{Research questions.} The author chose to study the role of a prescribed modulus at the double and multiple $L^1$ endpoints and to formulate \Probref{prob:line} for the bilinear case.

\smallskip
\noindent\textit{Assistance with the proofs.} The author used OpenAI's ChatGPT and Codex to explore proof strategies, develop mathematical arguments, and draft the proofs. The tools helped derive the estimate for two moving boundaries in \Secref{sec:upper}, construct the lattice examples in \Secref{sec:grid} and \Secref{sec:odd}, and estimate the contributions of intermediate radii in \Secref{sec:div}.
Further contributions concern the frequency decomposition in \eqref{eq:up-interior}, the lattice estimates in \Thmref{th:lattice} and the reduction to integer tests in \Secref{sec:line}, including the necessary growth of the radius in \eqref{eq:disjoint}.

\smallskip
\noindent\textit{Calculations and exposition.} The tools assisted with the choice of scales in \eqref{eq:grid-layers}, the separation of reflected rays in \Lemref{lem:rays}, the summation of errors in \eqref{eq:div-freeze}, and the category argument in \Corref{cor:osc}. They helped check the contribution of boundary cells, the estimates for partially truncated annuli, the passage to fixed functions, and the distinction between tests and full operator bounds. The author also used them to compare the cited results and questions and to revise the notation, statements, and organization of the proofs.

\smallskip
\noindent\textit{Author responsibility.} The author takes full responsibility for the manuscript, including the verification of all mathematical statements and proofs.

\Needspace{9\baselineskip}
\def\sectionname{}

\end{document}